\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,top=1.04in,bottom=1.04in,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,xcolor,tikz,fancyhdr,titlesec}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152F46}
\definecolor{pine}{HTML}{00675E}
\definecolor{rust}{HTML}{9D4C23}
\hypersetup{colorlinks,linkcolor=ink,citecolor=pine,urlcolor=pine,
pdftitle={The Tammes angle for every cardinality. A determinant formula and degree bounds for the cosine},
pdfauthor={},pdfsubject={Spherical packings and algebraic optimization},pdfcreator={LaTeX},bookmarksnumbered}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\textcolor{pine}{\thesection}}{.75em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{pine}}{\thesubsection}{.7em}{}
\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\noindent{\color{pine}\rule{.13\linewidth}{2.4pt}}\par
\vspace{.75em}
{\sffamily\bfseries\color{ink}\fontsize{22}{26}\selectfont\noindent
The Tammes angle for every cardinality\par}\vspace{.42em}
{\noindent\sffamily\color{pine}\fontsize{13.4}{16}\selectfont A determinant formula and degree bounds for the cosine\par}
\vspace{1.35em}
\noindent\textbf{\textcolor{pine}{Abstract.}}
We solve the Tammes problem for the optimal angular separation at every cardinality $N\ge2$. We give a finite formula for the largest possible minimum angle among $N$ points on the unit two-sphere and recover a packing attaining it. Integer determinants and univariate real roots produce a list containing an optimum. A radial displacement inequality bounds the score of every other entry. One optimal tuple has coordinates in a common number field of degree at most $3^{3N-4}$. A minimal positive equilibrium stress and a count of adjacent cubic vertices give the sharper bound $(74/5)^N$ for the degree of the cosine. The arguments allow continuous families of optimizers. Real quantifier elimination already gives exact algorithms. Our formula specifies the determinants, the root selection and the score. Its cost grows rapidly and it does not classify all optimal packings.

\medskip
{\small\noindent\textbf{MSC 2020}\quad 52C17, 52C35, 14P10, 13P15.\par
\par}

\section{The problem and the answer}\label{sec:intro}
How far apart can the closest two points be when $N$ points are placed on the unit sphere? Write $S^2=\{p\in\R^3:p\cdot p=1\}$ and put
\begin{equation}\label{eq:def}
 d_N=\max_{P\in(S^2)^N}\min_{i<j}\arccos(p_i\cdot p_j),
 \qquad c_*=\cos d_N=\min_{P\in(S^2)^N}\max_{i<j}p_i\cdot p_j .
\end{equation}
Angles are in radians unless degrees are indicated. Let $\Delta_N$ be the corresponding largest minimum chord. On $[0,\pi]$ the map $t\mapsto2\sin(t/2)$ is strictly increasing, so
\[
 \Delta_N=2\sin(d_N/2)=\sqrt{2-2c_*}.
\]
The half-angle $d_N/2$ is the largest possible angular radius of $N$ congruent caps with disjoint interiors. Indeed two open caps of radius $r\le\pi/2$ overlap exactly when their centers are at distance less than $2r$, by the triangle inequality and a shortest-arc midpoint.

The question goes back to Tammes's work on pollen grains \cite{histTammes}. We use the angular formulation of Musin \cite[\S1.1]{histMusin}. ProofAtlas problem \textbf{430} (1 January 2027) asks for this optimal separation for general $N$ \cite{atlas}. For $N=1$ there is no pair, so the problem starts at $N=2$, where antipodes give $d_2=\pi$.
For $N\ge3$ one prescription gives the value and an attaining packing.

An exact answer must do two things. It must exhibit a separation that can be attained and rule out every larger one. Here the same list serves both purposes. At least one of its entries is already an optimal packing, and each entry, even one far from the sphere, has a score bounded above by the separation of an actual packing. In particular a reader interested only in the formula may proceed directly from Theorem~\ref{thm:formula} to Section~\ref{sec:list}.

\newpage

\begin{theorem}[Finite determination]\label{thm:formula}
For $N\ge3$ set
\[
 m=3N-4,\qquad D=3^m,\qquad L=\binom{3m+1}{m}.
\]
Let $\mathcal V_N$ be the explicit list in Section~\ref{sec:list}. For a tuple of arbitrary real three-vectors put
\begin{equation}\label{eq:score}
 s(P)=\min_{i<j}\left(\|p_i-p_j\|-\big|\|p_i\|-1\big|-\big|\|p_j\|-1\big|\right).
\end{equation}
Then
\begin{equation}\label{eq:formula}
 \boxed{\displaystyle d_N=2\arcsin\left(\frac12\max_{P\in\mathcal V_N}s(P)\right).}
\end{equation}
The list contains an optimal unit tuple whose coordinates together generate a number field of degree at most $D$ over $\Q$. Projecting any maximizing tuple radially to $S^2$ produces an optimal packing, with any choice of unit vector at zeros. The determinants have order $L$, the univariate root degrees are at most $D$, and the numbers of list entries and the bit lengths of the input coefficients for the root operations are bounded by $2^{O(N)}$.
\end{theorem}

\begin{theorem}[Degree of the cosine]\label{thm:degree}
For every $N\ge2$,
\begin{equation}\label{eq:15}
 [\Q(c_*):\Q]\le
 \max\left\{2N,\frac{N}{100}\left(\frac{7\sqrt{18}}2\right)^N\right\}<15^N.
\end{equation}
More precisely, with $A=(7\sqrt{18}/2)(48/49)^{3/10}$,
\begin{equation}\label{eq:148}
 [\Q(c_*):\Q]\le\max\{2N,(N/156)A^N\}<(74/5)^N .
\end{equation}
\end{theorem}

The degree assertions concern algebraic numbers. The real angle in radians is returned by an inverse trigonometric function. The smaller bounds in Theorem~\ref{thm:degree} apply to the cosine alone. Section~\ref{sec:bounds} compares the fields that occur in these statements.

\subsection{What determination means here}
The value requested in \cite{atlas} is $d_N$. Formula~\eqref{eq:formula} determines it for every $N\ge3$, and the antipodal pair gives the remaining case. Its right side can be evaluated by a finite prescription depending only on $N$. The input to a root operation is an integer polynomial, and one takes its ordered distinct real roots with an explicit multiplicity test. Minima and maxima of finite nonempty lists can themselves be expressed using
\[
 \max(a,b)=\frac{a+b+\sqrt{(a-b)^2}}2,\quad \min(a,b)=a+b-\max(a,b).
\]
No optimized geometric parameter enters the list. No limiting procedure enters the evaluation. There is no assertion that radicals suffice for the univariate steps.

This interpretation has a consequence for historical claims. General real algebraic methods already imply a terminating exact algorithm. In particular the mere existence of an all-$N$ procedure cannot, by itself, support a priority claim. The contribution developed here is a specified determinant, a way to extract joint coordinates, a score which handles extraneous output, and bounds exploiting the contact geometry. The formula does not classify all optimizers, resolve the geometry of each individual size, or provide a practical table of new values.

\subsection{A general algebraic benchmark}
Introduce just one scalar parameter $w$ and impose the conditions
\[
 -1\le w\le1,\qquad \exists P\in(S^2)^N\quad
             p_i\cdot p_j\le w\quad(i<j).
\]
The resulting subset of the line is exactly $[c_*,1]$. Real quantifier elimination gives a Boolean combination of rational polynomial sign conditions in $w$ \cite{renegar,basu,bpr}. At an interior point of $[-1,1]$ where none of its nonzero polynomials vanishes, all signs are locally constant. The left endpoint is therefore algebraic, with $-1$ covered separately. Isolating the roots and testing the resulting cells recovers the endpoint exactly. Substituting it and sampling the feasible set gives an algebraic witness as well. This argument makes clear why a formula that merely says to eliminate all coordinates leaves room for a more specific construction.

One can already obtain a quantitative comparison. Fix a nearest pair and the coordinates below so the quantity to minimize is itself one coordinate $z$. The feasible set in $\R^m$ is compact and defined by integer polynomial equations and inequalities of degree at most two. On a connected component containing a global minimizer, the degree bound of Jeronimo, Perrucci and Tsigaridas \cite[Theorem~1]{jpt} with degree parameter two gives
\[
 [\Q(c_*):\Q]\le 2^{m-1}2^m=2^{6N-9}.
\]
Here $m=3N-4$ and the objective is linear. This is one direct application of their general estimate, without any claim about the best bound derivable from general methods. The deformation approach to sampling minimizers in \cite{jp} also handles nonisolated minima. Generic critical-point degree formulas such as \cite{nr} concern a different regime. The equal distances, symmetries and possible motions in the present system give no warrant to assume genericity.

\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents
\endgroup

\newpage
\section{Construction of the finite list}\label{sec:list}
The first proof allows the points to move off the sphere. Near an optimum a differentiable penalty selects a sequence of stationary points of one polynomial associated with a graph. A determinant then retains a linear form in all coordinates at once. Its coefficients in a second variable separate the coordinates even if many limiting solutions coincide in an individual projection. The final comparison uses only the triangle inequality.

The degree proof stays on the sphere. A positive dependence among contact gradients is reduced to minimal support, its degree-two chains are contracted, and a system of contact and equilibrium equations is intersected with coordinate slices. The dimensions of the resulting groups of variables control a multihomogeneous count. These two arguments use different graphs. In particular, a pair which is a contact in a limit need never have incurred a strict penalty along the sequence.

\medskip
\noindent 
Fix $N\ge3$. Throughout the first proof, identify $x\in\R^m$ with the tuple given by
\begin{equation}\label{eq:gauge}
 p_1=(0,0,1),\qquad p_2=(x_1,0,x_2),\qquad
 p_j=(x_{3j-6},x_{3j-5},x_{3j-4})\quad (3\le j\le N).
\end{equation}
Write $z=x_2$ and $c_{ij}=p_i\cdot p_j$. Thus $c_{12}=z$ identically. We prescribe neither the sign of $x_1$ nor any norm constraint on the entries of the list. Use simple planar graphs $G$ on $N$ vertices that contain the ordered mark $(1,2)$ on an edge. Use one representative up to permutations fixing both marks, or the explicit enumeration with repetitions in Section~\ref{geo:graphs}. Allow isolated vertices.

\subsection{Step 1. Form one polynomial for each graph}
Use independent indeterminates $e,q,T$. Norm squares in the following formula are polynomial sums of squares.
\begin{align}
 W_G(x,e)&=\sum_{i=2}^N(\|p_i\|^2-1)^2+
 \sum_{\{i,j\}\in E(G)}(c_{ij}-z)^2+ez+e^2\sum_{\nu=1}^m x_\nu^4,
 \label{eq:W}\\
 h_q(x)&=\sum_{\nu=1}^m q^{\nu-1}x_\nu .\label{eq:h}
\end{align}
The marked edge contributes an identically zero square. Take all $x$-monomials of total degree at most $2m+1$ as both row and column indices in the same order. At index $x^\alpha$ the row consists of the coefficients in $x$ of
\begin{equation}\label{eq:matrix}
 \begin{cases}
 (T-h_q(x))x^\alpha,& \alpha_\nu\le2\text{ for all }\nu,\\[2pt]
 (x^\alpha/x_i^3)\,\partial_{x_i}W_G,
       & i=\min\{\nu:\alpha_\nu\ge3\}\text{ otherwise}.
 \end{cases}
\end{equation}
Let $A_G(e,q,T)$ be the determinant. Extract
\begin{equation}\label{eq:lowest}
 P_G(q,T)=[e^{v_G}]A_G,\qquad
 v_G=\min\{v\ge0:[e^v]A_G\ne0\text{ in }\Z[q,T]\}.
\end{equation}
Use the whole coefficient polynomial before assigning any numerical value to $q$ or $T$. The nonvanishing argument below makes this instruction unconditional.

\subsection{Step 2. Choose a univariate root}
For every integer $0\le a\le(m-1)D$ and every $0\le r<D$ put $B(q,T)=\partial_T^r P_G(q,T)$. Take each real $b$ with
\begin{equation}\label{eq:simple}
 B(a,b)=0,\qquad B_T(a,b)\ne0.
\end{equation}
Here $B_T$ denotes differentiation in $T$. A zero specialization and a nonzero constant contribute no roots. Differentiation precedes the simplicity test. In particular the rule does not discard all of the information at a multiple root of $P_G(a,T)$.

\subsection{Step 3. Recover one tuple from each choice}
Set $b_0=b$ and for $1\le k<m$ form
\begin{equation}\label{eq:jet}
 b_k=-\frac{[u^k]B\bigl(a+u,\sum_{j=0}^{k-1}b_j u^j\bigr)}{B_T(a,b)} .
\end{equation}
Extract the $m$ coordinates from the polynomial identity
\begin{equation}\label{eq:readout}
 \sum_{\nu=1}^m x_\nu q^{\nu-1}=\sum_{j=0}^{m-1} b_j(q-a)^j,
 \qquad
 x_\nu=\sum_{j=\nu-1}^{m-1}\binom{j}{\nu-1}(-a)^{j-\nu+1}b_j .
\end{equation}
Use the constant-power convention $0^0=1$ in the expansion. Append the tuple~\eqref{eq:gauge} to $\mathcal V_N$. One may keep repeated tuples. In particular there is no step that checks whether the polynomial on the right is an exact root for every $q$. Such an identity is used to prove that the list contains a witness. For every other entry the score in~\eqref{eq:score} suffices.

\section{Selecting a packing by a differentiable penalty}\label{geo:selection}

The list construction has to recover just one optimal tuple. This changes
what we need from a perturbation. A single convergent sequence of critical
points suffices, even if the critical set at parameter zero has many
components of different dimensions. We construct the sequence by global
minimization in the proof. All the operations in the formula itself are
independent of that minimization.

\subsection{The role of the marked edge}

Assume throughout this section that $N\ge 3$. On the product of $N$ unit
spheres the largest pairwise inner product is a continuous function. Its
minimum $c_*=\cos d_N$ is attained by compactness. A regular $N$-gon on an
equator gives positive separation, so $c_*<1$ and every minimizing tuple
has distinct entries. Three unit vectors cannot be pairwise antipodal,
so $c_*>-1$. These strict inequalities allow us to use any nearest pair
to fix the rotational freedom.

Order the two points of such a pair as $p_1,p_2$. An orthogonal change of
coordinates puts $p_1$ at the north pole and $p_2$ in the plane of the first
and third coordinate axes. The first coordinate of $p_2$ is nonzero. We
allow both signs, so the variables in the stated coordinate convention run
over all of $\R^m$ without a boundary condition. At the chosen optimum,
denoted by $x^0$, we have $z=c_*$ and $c_{ij}\le z$ for every pair. The
identity $c_{12}=z$ holds even away from the unit spheres.

Write $t_+=\max\{t,0\}$ and put
\begin{align}
 a_i(x)&=\|p_i\|^2-1,\qquad g_{ij}(x)=c_{ij}-z,\nonumber\\
 F(x)&=\sum_{i=2}^N a_i(x)^2+\sum_{i<j}g_{ij}(x)_+^2,
       \qquad H(x)=\sum_{\nu=1}^m x_\nu^4,\label{geo:F}\\
 \Phi_e(x)&= F(x)+e z+e^2 H(x),\qquad 0<e\le1.\label{geo:phi}
\end{align}
Here $a_1=0$ and $g_{12}=0$ identically. The zero set of $F$ is exactly
the set of unit tuples in this frame for which the marked pair attains
the largest inner product. Minimizing $z$ over that set therefore gives
$c_*$. Without the marking one would have to specify separately how the
objective value is related to the point variables.

Dividing \eqref{geo:phi} by $e$ exhibits the familiar quadratic penalty
with coefficient $1/e$ \cite[Sec.~17.1]{geoNW}. The additional term
$eH$ tends to zero on bounded sets. Its algebraic purpose is to give the
highest powers of $e$ in the gradient a particularly simple monomial
form. The fourth powers also ensure coercivity for each fixed $e>0$,
because $H(x)\ge\|x\|^4/m$ while $|z|\le\|x\|$. Each $\Phi_e$ thus
attains its infimum. We next bound the minimizers uniformly as $e$
decreases.

\subsection{A residual bound without a constraint qualification}

For an arbitrary $x$, write $p_i=r_i u_i$ with $r_i=\|p_i\|$ and
$\|u_i\|=1$, choosing $u_i$ arbitrarily when $r_i=0$. The product $r_i r_j$
lies between $r_i^2$ and $r_j^2$. Consequently,
\[
 |u_i\cdot u_j-c_{ij}|
 \le |1-r_i r_j|\le\max\{|a_i|,|a_j|\}.
\]
The right-hand side also controls the error for a zero vector. Put
$A(x)=\sqrt{F(x)}$. For every pair the preceding estimate gives
\[
 u_i\cdot u_j
 \le z+(g_{ij})_+ +\max\{|a_i|,|a_j|\}
 \le z+\sqrt{2}\,A(x).
\]
The last inequality uses the sum of two squares already present in $F$.
Taking the maximum over the projected tuple proves the global inequality
\begin{equation}
 c_*\le z+\sqrt{2}\,A(x)\qquad (x\in\R^m).
 \label{geo:global}
\end{equation}
In particular, lowering the marked inner product below the true optimum
forces a measurable violation of the constraints.

\begin{proposition}\label{geo:residual}
Let $x(e)$ be any global minimizer of $\Phi_e$, and write $z(e)=x_2(e)$.
With $\kappa_N=1/\sqrt{2}+\sqrt{N-1/2}$ one has
\begin{align}
 A(x(e))&\le \kappa_N e,\qquad H(x(e))\le N-\tfrac12,\label{geo:small}\\
 -\sqrt{2}\,\kappa_N e&\le z(e)-c_*\le (N-1)e.\label{geo:z}
\end{align}
Every accumulation point as $e\downarrow0$ represents an optimal tuple,
with the marked pair still nearest.
\end{proposition}

\begin{proof}
The coordinate blocks in $x^0$ are unit vectors with at most three
entries, so the sum of fourth powers in each block is at most one.
Comparing $\Phi_e(x(e))$ with $\Phi_e(x^0)$ gives, with $A=A(x(e))$,
\[
 A^2+e(z(e)-c_*)+e^2 H(x(e))\le e^2(N-1).
\]
Use \eqref{geo:global} in the middle term, divide by $e^2$ and complete
the square to obtain
\begin{equation}
 \left(\frac{A}{e}-\frac{1}{\sqrt{2}}\right)^2+H(x(e))
 \le N-\tfrac12.
 \label{geo:square}
\end{equation}
This proves \eqref{geo:small}. The initial comparison and
\eqref{geo:global} give the two sides of \eqref{geo:z}.
Bounded fourth powers give a convergent subsequence along any sequence
of parameters tending to zero. At its limit $x^*$ we have $F(x^*)=0$
and $x_2^*=c_*$. These two identities imply the assertion.
\end{proof}

The estimate controls the squared penalty by $\kappa_N^2 e^2$. It also gives
a finite-parameter bound on the projected tuple. Its maximum inner product
is between $c_*$ and $c_*+(N-1+\sqrt{2}\kappa_N)e$. Such a value estimate
does not give a rate of convergence of the coordinates to a prescribed
optimizer. The set of optimizers can contain different shapes. For the
determinant argument the freedom to pass to a subsequence is essential
to the way we use compactness.

\subsection{Contacts as exposed edges}

For a tuple of distinct unit vectors let its contact graph have the
pairs of largest inner product as edges. Planarity and the restrictions
on vertex degrees enter contact graph methods for individual sizes,
as in \cite[Sec.~3]{histMT14}. We will need properties inherited by
\emph{every subgraph} of a contact graph. No local jamming condition
is imposed on its vertices. For a discussion of the distinction between
local and collective motions of spherical codes, see \cite{histRigidity}.

\begin{lemma}\label{geo:planar}
The contact graph of any $N\ge3$ distinct points on the unit two-sphere
is planar and has maximum degree at most five. The straight segment between
the endpoints of each contact is an exposed edge of the convex hull.
\end{lemma}

\begin{proof}
Write $c$ for the largest inner product, so $-1<c<1$. For a contact $ij$,
the functional $v\mapsto(p_i+p_j)\cdot v$ takes value $1+c$ at both
endpoints and value at most $2c<1+c$ at every other point. Thus the
maximizing face is precisely $[p_i,p_j]$. Distinct such segments can
meet only at a common endpoint, since a strict convex combination
attaining a maximum forces both of its terms to attain it.

The positive supporting value $1+c$ supplies an embedded drawing even if
the origin lies outside the convex hull. Each point $w$ on the exposed
segment is the farthest point of the hull on the ray through $w$ from
the origin. Indeed a larger positive multiple would exceed the supporting
value. Each vertex has the same property by its own unit supporting
normal. Radial projection is therefore injective on the union of vertices
and exposed segments, which avoids the origin. It sends the segments to
shorter great-circle arcs. Removing a point of the sphere off this finite
drawing gives a plane embedding.

For a neighbor $j$ of $i$ put
\[
 v_{ij}=\frac{p_j-cp_i}{\sqrt{1-c^2}}.
\]
These are unit vectors in the tangent plane at $p_i$. Two different
neighbors $j,h$ satisfy
\[
 v_{ij}\cdot v_{ih}
 =\frac{p_j\cdot p_h-c^2}{1-c^2}
 \le \frac{c}{1+c}<\tfrac12.
\]
Six directions on a circle would have a pair separated by at most
$\pi/3$, which contradicts this inequality.
\end{proof}

\subsection{From inequalities to stationary polynomial equations}

Let $G_e$ consist of the marked edge and precisely those other pairs for
which $g_{ij}(x(e))>0$. The sign is evaluated at the unconstrained
minimizer. Putting all the contacts of a limiting optimizer into $G_e$
could introduce terms whose derivatives at that minimizer are incorrect.
In particular one cannot first classify contact graphs and then take
only graphs that are maximal with respect to edge inclusion.

\begin{proposition}\label{geo:stationary}
There are a graph $G$ from the list, a sequence $e_n\downarrow0$ and a
sequence $x^{(n)}\to x^*$ with $x^*$ optimal in the marked frame such
that
\begin{equation}
 \nabla_x W_G(x^{(n)},e_n)=0\qquad(n\ge1).
 \label{geo:grad}
\end{equation}
Every edge of $G$ is a contact at $x^*$. The graph can be chosen with
maximum degree at most five.
\end{proposition}

\begin{proof}
Start, for instance, at $e=1/n$. Choose one minimizer for each parameter
and pass to a converging subsequence by Proposition~\ref{geo:residual}.
There are only finitely many subsets of the pairs, so a further infinite
subsequence has the same graph $G_e=G$. For every unmarked edge the
positive residual tends to zero by \eqref{geo:small}. Its limiting
inner product is $c_*$. The same equality holds for the marked pair by
\eqref{geo:z}. Thus $G$ is a subgraph of the contact graph at $x^*$,
and Lemma~\ref{geo:planar} applies. There is no requirement that a
drawing at a positive parameter be a spherical packing.

The function $t\mapsto t_+^2$ is continuously differentiable with
derivative $2t_+$, including at $t=0$. Hence at each chosen minimizer
the gradient of $\Phi_e$ equals that of the polynomial $W_G$. A strictly
violated inequality contributes the gradient of $g_{ij}^2$, a tie or
slack inequality contributes zero, and $g_{12}$ vanishes identically.
Unconstrained minimality proves \eqref{geo:grad}. Finally, if the list
uses a different representative, apply a single permutation fixing $1,2$
to the entire subsequence. The permutation acts on the free three-entry
blocks, preserves $\Phi_e$, and carries $W_G$ to the polynomial for the
new graph. The stationary equations are carried along with it.
\end{proof}

\subsection{A necessary cycle in the selected graph}

There is a further restriction on the graph in
Proposition~\ref{geo:stationary}. We derive it because the graph of
strict violations can lose edges of the limiting contact graph. A
condition on the full contact graph need not survive this loss. The
estimate \eqref{geo:square} lets us pass to a force balance supported
on the smaller graph itself.

\begin{proposition}\label{geo:stress}
Write $P^*=(p_1^*,\ldots,p_N^*)$ for the limiting tuple in
Proposition~\ref{geo:stationary}. There are real edge weights
$w_{ij}=w_{ji}$, taken to be zero off $G$, with
\begin{equation}
 \sum_{i<j}w_{ij}=1,\qquad
 \sum_{j\ne i} w_{ij}(p_j^*-c_*p_i^*)=0\quad(1\le i\le N).
 \label{geo:balance}
\end{equation}
All weights except possibly $w_{12}$ are nonnegative. In particular
$G$ contains a cycle.
\end{proposition}

\begin{proof}
Along the selected sequence define
\[
 w_{ij}(e)=\frac{2(g_{ij}(x(e)))_+}{e}\quad(ij\ne12),\qquad
 w_{12}(e)=1-\sum_{\substack{i<j\\ ij\ne12}}w_{ij}(e),
 \qquad
 \mu_i(e)=\frac{2a_i(x(e))}{e}.
\]
Each unmarked weight and each normal coefficient $\mu_i(e)$ has
absolute value at most $2\kappa_N$. The marked weight is bounded as a
consequence, since $N$ is fixed. On dividing the differential of
$\Phi_e$ by $e$ at $x(e)$, the coefficient of $dz=dc_{12}$ is precisely
$w_{12}(e)$. This gives
\[
 0=\sum_{i<j} w_{ij}(e)\,dc_{ij}
     +\sum_{i=2}^N\mu_i(e)\,da_i + e\,dH
\]
as an identity of linear forms on the free coordinates. Take a common
convergent subsequence of the coefficients. The last term vanishes in
the limit by boundedness of $x(e)$. On tangent vectors to the unit
spheres satisfying the frame constraints, all $da_i$ vanish as well.
The limiting combination of $dc_{ij}$ thus annihilates every such
vector.

To remove the frame constraints, consider an arbitrary tuple of tangent
vectors. Subtract an infinitesimal rotation $p_i^*\mapsto \omega\times p_i^*$
whose velocity at $p_1^*$ equals the first tangent vector. The remaining
freedom to rotate about $p_1^*$ changes the second spatial component of
the velocity at $p_2^*$ by an arbitrary amount, because the first spatial
component of $p_2^*$ is nonzero. This makes the adjusted velocities
admissible in the frame. Each $dc_{ij}$ annihilates every common rotation,
so the combination vanishes on the entire tangent space. Now move one
point at a time. Projecting $\sum_{j\ne i}w_{ij}p_j^*$ onto its tangent
plane gives the second equality of \eqref{geo:balance}, since every
edge with nonzero weight is a contact. The first equality holds before
and after passage to the limit.

The edges of nonzero weight form a nonempty graph by that first
equality. No vertex can have just one such incident edge. Its lone
summand in the balance equation would have length
$|w_{ij}|\sqrt{1-c_*^2}>0$. Deleting isolated vertices leaves a finite
nonempty graph of minimum degree at least two. A longest simple path
has an endpoint joined to an earlier vertex besides its predecessor,
which yields a cycle.
\end{proof}

The sign at the marked edge matters. The usual nonnegative equilibrium
condition for the full contact graph, as used in
\cite[Sec.~4]{histMT14}, concerns a different selection of weights.
In \eqref{geo:balance} the marked edge absorbs the change of the
threshold in \emph{all} the residuals. The proof of the cycle condition
uses only the sum and the balance equations. It allows zero weights at
the mark and on other edges. In particular the cycle need not be
specified in advance or assumed to pass through vertex $1$.

\begin{corollary}\label{geo:degreeTwo}
If the graph of strict violations with its marked edge, fixed along the
chosen sequence, has maximum degree two, then $d_N=2\pi/h$ for an integer
$3\le h\le N$. In particular, one cycle component of this graph consists
of a regular great-circle polygon at the limit.
\end{corollary}

\begin{proof}
Keep the edges of nonzero weight in \eqref{geo:balance} and discard
isolated vertices. Every remaining component is a cycle, and every
vertex of such a cycle already has its full degree in $G$. At a vertex
the two tangent directions toward its neighbors are distinct. Otherwise,
since their angular distances are equal and strictly between $0$ and
$\pi$, the neighbors would coincide. A linear relation with two nonzero
coefficients between these unit directions forces them to be opposite,
with the two coefficients equal. This argument applies even at the
marked edge without an a priori assumption on its sign.

Starting with an edge of one cycle, its two endpoints determine a unique
great circle. The opposite directions force the next arc to continue
along this same circle in the same sense. Induction gives a closed
traversal of the great circle in steps of length $d_N$. The drawing in
Lemma~\ref{geo:planar} has no overlapping arc interiors. The traversal
therefore makes exactly one turn. If $h$ is the cycle length, this means
$h d_N=2\pi$.
\end{proof}

As a concrete check, at $N=3$ the only possible selected graph is the
triangle, since a cycle is required. The corollary gives $d_3=2\pi/3$.
For $N=4$ it excludes both the triangle with an isolated point and the
four-cycle. In fact, for unit vectors $u_1,\ldots,u_4$ the inequality
\[
 0\le \Big\|\sum_{i=1}^4 u_i\Big\|^2
 \le 4+12\max_{i<j} u_i\cdot u_j
\]
gives $c_*\ge-1/3$, attained by the normalized sign vectors in three
coordinates with sign product $+1$. Thus $d_4$ lies strictly between
$\pi/2$ and $2\pi/3$. In fact equality in the displayed bound forces
all six inner products to equal $-1/3$. The three unit contact directions
at each point then have pairwise inner products $-1/2$, by the tangent
calculation in Lemma~\ref{geo:planar}. Any two of these directions are
independent. As soon as one weight at a vertex is nonzero, the balance
equation forces all three to be nonzero. Starting at any nonzero edge
shows that the selected graph is the entire tetrahedral graph.
These exclusions concern a graph that can carry
the minimizing sequence. They say nothing about whether the unused
graphs have real stationary points of their own.

\section{Enumerating the marked planar graphs}\label{geo:graphs}

Taking all subsets of the possible pairs would cost $2^{\binom N2-1}$
choices, even after marking the first pair. Taking all labelings of a
planar graph could also introduce an unwanted factorial. We describe
a direct enumeration that permits repeated outputs and handles isolated
vertices. Its ingredients are the encoding of a plane spanning tree and
the noncrossing pairing of the remaining half-edges, familiar from the
enumeration of tree-rooted maps \cite{geoMullin,geoBernardi}. In the
present problem we can require that the distinguished edge lie in the
tree. This makes it possible to record the ordering of the first two
vertices without a separate choice of labels.

\begin{proposition}\label{geo:count}
For $N\ge3$ there is a list covering all simple planar graphs with
$N$ vertices and an ordered edge, up to isomorphism respecting the order
of that edge. The number of descriptions before discarding invalid ones
is at most
\begin{equation}
 2^{N-2}4^{N-1}
 \sum_{j=0}^{2N-5}\binom{2j+2N-3}{2N-3}4^j
 <2^{13N}.
 \label{geo:graphbound}
\end{equation}
The list can be formed without a planarity test.
\end{proposition}

\begin{proof}
First take a rooted ordered tree on $N$ vertices. Label the root $1$
and its first child $2$, then label the remaining vertices in order of
first encounter during a contour traversal. A rooted ordered tree is
a tree in which the children at each vertex occur in a linear order.
Drawing them in that order specifies a cyclic order of incident edges
at every vertex and a corner at the root from which the traversal starts.
A corner is a sector between successive incident tree half-edges in
cyclic order. A leaf has one corner. Thus the number of corners is the
sum of the tree degrees, $2N-2$.

Thicken this embedded tree on the sphere by taking a small disk at each
vertex and a thin band along each edge. The resulting closed neighborhood
is a disk, as can be seen by adding one new leaf and its band at a time.
Its complementary closed disk has on its boundary one interval for each
tree corner, in contour order. For each $0\le j\le2N-5$ distribute $2j$
endpoints among the $2N-2$ intervals, recording only their counts in each
interval. The boundary orientation orders the endpoints within an interval.
Choose a noncrossing perfect matching of these $2j$ positions, with the
empty matching allowed for $j=0$. Draw its arcs in the complementary disk.
Join each endpoint to the vertex of its corner through the corresponding
sector. Within one sector these small extensions form a fan and meet only
at their common vertex. This constructs a plane graph. Discard it if it
has a loop or repeated edge. Finally delete any subset of the tree edges
other than the marked edge $12$, keeping all vertices. All outputs are
simple planar graphs with the prescribed ordered edge.

For coverage, start from an arbitrary graph in the proposition. Its
components admit disjoint plane drawings in separate disks. Connect
consecutive components by bridges along the exterior, choosing accessible
vertices on the outer faces and placing the disks in a row. Isolated
vertices pose no difficulty. The resulting simple connected plane graph
has a spanning tree containing all these bridges and the marked edge.
Indeed they form a forest, which can be extended by adding edges joining
different tree components. Root the tree at the tail of the mark and
begin the contour so that the first tree step follows the mark. The
induced order on the tree is one of the orders enumerated above.

Choose the thickening narrow enough that each edge outside the tree
meets it only in small initial and terminal portions. What remains of
those edges gives just such a noncrossing matching. By Euler's formula
a simple connected plane graph on $N\ge3$ vertices has at most $3N-6$
edges. To see the inequality also in the presence of bridges, count a
bridge twice on its incident face. A facial walk of length one would
give a loop and a walk of length two would require parallel edges or a
component consisting of a lone edge. Hence $3f\le2E$ for $f$ faces and
$E$ edges, and $N-E+f=2$ gives the bound. The number of edges outside
the tree is therefore at most $(3N-6)-(N-1)=2N-5$. Deleting the added
bridges recovers the original graph with the correct order of the mark.

It remains to count the choices. The outward and return steps of the
tree traversal give a balanced word of length $2N-2$ determining the
ordered tree, so there are at most $4^{N-1}$ trees. The endpoint counts
are weak compositions of $2j$ into $2N-2$ parts. In contour order, record
the first and second occurrence of each matched pair by opening and
closing parentheses. Noncrossing forces a closing parenthesis to match
the latest unmatched opening one. This gives at most $4^j$ matchings.
The $N-2$ unmarked tree edges have independent deletion choices. This
proves the first bound in \eqref{geo:graphbound}. For the second, bound
the binomial coefficient by $2^{2j+2N-3}$ and sum the geometric series,
obtaining at most
\[
 2^{5N-7}\sum_{j=0}^{2N-5}16^j
 < 2^{5N-7}16^{2N-4}<2^{13N}.
\]
\end{proof}

For example, consider a triangle on vertices $1,2,3$ with marked edge
$12$ and a fourth, isolated vertex. One may use the tree path
$1,2,3,4$, add one matched pair in corners of $1$ and $3$, and delete
$34$. A missing vertex in a proposed list would change the number of
free coordinates and the norm penalties. Deleting only the edge
preserves both. At the other extreme, a triangulation on the sphere
uses the upper endpoint $j=2N-5$ for every spanning tree.

The enumeration deliberately pays for many possible embeddings. More
specialized recursive methods for generating classes of planar graphs
up to isomorphism are developed by Brinkmann and McKay \cite{geoBM}.
Here repeated outputs leave the maximum in the formula unchanged.
Lemma~\ref{geo:planar} and Proposition~\ref{geo:stress} permit two
optional exclusions after deletion. One may discard every graph of
maximum degree above five and every forest. These tests use only the
abstract graph, and at least one graph carrying the stationary sequence
survives both.

\section{A determinant for finite limits of stationary points}
\label{alg:matrix}

The geometric argument gives a sequence, a single graph and an
optimal limit. We now fix a graph $G$ and ask a purely algebraic
question. As $e$ tends to zero, which finite limits of solutions of
\[
 g_i(e,x)=0,\qquad
 g_i(e,x)=\partial_{x_i} W_G(x,e),\qquad 1\le i\le m,
\]
must we allow? The equations at $e=0$ alone lose information.
For instance, an unused vertex may move on its whole sphere at
$e=0$, while for nonzero $e$ the quartic term imposes additional
conditions on that vertex. We retain the perturbation during
elimination. The argument needs neither a choice of continuous
solutions in $e$ nor a count of the isolated solutions at $e=0$.

\subsection{The coefficient matrix and its two degree bounds}

Write $M_G(e,q,T)$ for the matrix in the construction and
$A_G(e,q,T)$ for its determinant. Its design can be understood
through Macaulay's elimination matrix \cite{alg:mac}. Introduce a
homogenizing variable $x_0$, homogenize the $g_i$ to degree three,
and add the linear form $Tx_0-h_q(x)$. The homogeneous monomials
of degree $2m+1$ in $x_0,\ldots,x_m$ correspond bijectively to
the affine monomials of degree at most $2m+1$. Every such homogeneous
monomial is divisible by one of
\[
 x_1^3,\ldots,x_m^3,x_0.
\]
Assign it to the first divisor on this list. Dividing by that divisor,
multiplying by the corresponding equation and setting $x_0=1$ gives
precisely the stated row. In particular the linear equation is used
only after all the cubic divisibility tests fail. This explains why
the number of rows carrying the unknown $T$ is much smaller than
the order of the determinant.

For clarity, call an exponent vector $\alpha$ \emph{standard} when
$0\le\alpha_i\le2$ for every $i$. The set of standard vectors has
cardinality $D=3^m$ and maximum total degree $2m$. All are present
among the $L=\binom{3m+1}{m}$ indices. Multiplication by $T-h_q$
therefore stays within the degree bound on the corresponding rows.
On any other row the division by $x_i^3$ frees exactly the three
degrees needed for $g_i$. In particular no row involves discarding
higher powers of $x$.

\begin{lemma}\label{alg:degree}
The determinant $A_G$ has integral coefficients and satisfies
\[
 [e^{2(L-D)}T^D]\,A_G=4^{L-D}.
\]
Every monomial $e^\nu q^sT^t$ with nonzero coefficient satisfies
\[
 \nu\le 2(L-D),\qquad s+(m-1)t\le (m-1)D.
\]
\end{lemma}

\begin{proof}
Write $g_i=g_i(0,x)+e\,\partial_{x_i}z+4e^2x_i^3$.
In a nonstandard row $\alpha$ the coefficient of $e^2$ is $4$
in column $\alpha$ and zero in every other column. In a standard
row the coefficient of $T$ is $1$ in column $\alpha$ and zero
elsewhere. To obtain the two indicated powers simultaneously
requires all these diagonal choices. They form one term with
positive sign because both index orders agree. Integrality follows
from the polynomial expressions for the rows.

Put weight one on $q$, weight $m-1$ on $T$ and weight zero on $e$.
Every entry in a standard row has weight at most $m-1$. No other
row involves $q$ or $T$. Each determinant product uses one entry
from each row, proving the asserted support bound.
\end{proof}

The displayed coefficient proves nonvanishing at the high end
of the perturbation. For limits we need the opposite end. Recall that
$v_G$ in~\eqref{eq:lowest} is defined to be the smallest exponent with
$[e^{v_G}]A_G\ne0$ in $\mathbb Z[q,T]$, and write
\[
 A_G=e^{v_G}\big(P_G(q,T)+e\,C_G(e,q,T)\big).
\]
This extracts the common power of $e$ from the entire determinant.
Taking the leading term of each coefficient in $q,T$ separately
could change the relative sizes of those coefficients and destroy
the root identity. Even the degree in $T$ can drop. For example,
$(eT-1)(T-2)$ at $e=0$ retains the root $2$ and loses the root
that diverges like $1/e$.

The use of perturbations in elimination has an extensive history.
Canny's generalized characteristic polynomial addresses systems
with excess solutions, including solutions at infinity
\cite{alg:canny}. Rojas takes the lowest coefficient of a perturbed
toric resultant and relates its linear factors to the geometry of
the zero set \cite[Main Theorem]{alg:rojas}. Pogudin studies
components that can persist under changes of perturbation
\cite{alg:pogudin}. Our application uses just one implication from
a finite limiting solution to a polynomial identity. It permits us
to work directly with a determinant, including any extra factors
it carries, without dividing by a complementary minor or proving
that every surviving factor has a geometric interpretation.

\subsection{Passing to the limit}

\begin{proposition}\label{alg:limits}
Suppose $e_n\ne0$, $e_n\to0$, and $x^{(n)}\in\C^m$ satisfy
$g_i(e_n,x^{(n)})=0$ for all $i$. If $x^{(n)}\to y\in\C^m$ then
\[
                     P_G(q,h_q(y))=0\quad\text{in }\C[q].
\]
For a fixed graph there are at most $D$ distinct finite limits
of this kind, allowing arbitrary sequences.
\end{proposition}

\begin{proof}
Let $v(x)$ be the column with entries $x^\alpha$ in the chosen
order. Its constant entry is $1$. At each $n$ we have
\[
 M_G(e_n,q,h_q(x^{(n)}))\,v(x^{(n)})=0.
\]
The standard rows vanish by the substitution for $T$, and the
others vanish by the gradient equations. Taking the determinant
over $\C(q)$ and dividing by the nonzero scalar $e_n^{v_G}$ gives
\[
 P_G(q,h_q(x^{(n)}))+
 e_n C_G(e_n,q,h_q(x^{(n)}))=0.
\]
All coefficients here are continuous functions of $e_n$ and
$x^{(n)}$. Taking limits coefficient by coefficient proves the
identity. Finally the map $y\mapsto h_q(y)$ is injective by
comparison of coefficients. Distinct limits thus give distinct
roots of the same nonzero polynomial in $\C(q)[T]$, whose degree
is at most $D$.
\end{proof}

This finiteness concerns the selected limits for one fixed stationary
system. The original packing problem may admit continuous motions
at the optimum. The argument places no finiteness restriction on
the configurations obtainable by such motions.

\begin{example}[Loss of a degree under specialization]
Consider the row rule in one variable with $h=x$ and with the
auxiliary cubic $g=4e^2x^3+e(x^2-x)$. In the order $1,x,x^2,x^3$
the matrix and determinant are
\[
 \begin{pmatrix}
 T&-1&0&0\\
 0&T&-1&0\\
 0&0&T&-1\\
 0&-e&e&4e^2
 \end{pmatrix},
 \qquad e(4eT^3+T^2-T).
\]
At $e=0$ the equation $g=0$ imposes no condition at all. The
first nonzero determinant coefficient gives $T(T-1)$. For $e>0$
the cubic has the root zero and two other roots obtained from
$4ex^2+x-1=0$. The positive one equals $2/(1+\sqrt{1+16e})$
and tends to one, while the negative one diverges. This small
model illustrates both the common power of $e$ and the drop in
degree after it is removed.
\end{example}

\subsection{What factors can survive?}

The next observation clarifies the structure of $P_G$. It is optional
for the construction. The recovery argument below uses only one
known polynomial root and the degree bounds.

\begin{proposition}\label{alg:split}
Over $\C$ one can write
\[
 P_G(q,T)=a(q)\prod_{\ell=1}^s(T-h_q(y^{(\ell)}))
\]
with $a(q)\ne0$, $0\le s\le D$ and $y^{(\ell)}\in\C^m$.
Repetitions are allowed.
\end{proposition}

\begin{proof}
First replace $q^{i-1}$ by independent variables $U_i$ and allow
arbitrary polynomials of degree at most three in place of the
$g_i$. The determinant is homogeneous of degree $D$ in $(T,U)$
or zero. At the special system $x_i^3-x_i=0$ the $D$ points of
$\{-1,0,1\}^m$ are simple. Also the coefficient of $T^D$ is one,
as the nonstandard rows reduce to $x^\alpha$ plus terms of lower
total degree. In a complex Euclidean neighborhood of that system,
all $D$ distinct points persist by the implicit function theorem,
and the coefficient of $T^D$ remains nonzero. Each point $y$ gives
a factor $T-\sum_i U_i y_i$ by evaluation. These distinct monic
factors exhaust the degree.

The set consisting of zero and all completely split forms of
degree $D$ is Zariski closed. Indeed its projectivization is the
image of the product of $D$ projective spaces of linear forms under
multiplication. This morphism has closed image by projectivity,
and taking the affine cone adds the origin. This is the Chow
variety of completely decomposable forms in projective terminology
\cite{alg:torrance,alg:projective}. Since the determinant coefficients
are polynomial in the input coefficients, the splitting condition
holds everywhere by Zariski density of the Euclidean neighborhood.

Return to the gradients with parameter $e$. The first nonzero
coefficient in $e$ of the determinant with variables $U_i$ is
also split, by dividing by the common power of $e$ and taking the
limit. Such a coefficient exists by the diagonal argument.
No nonzero linear form in $(T,U)$ becomes the zero polynomial
under $U_i=q^{i-1}$, by linear independence of
$T,1,q,\ldots,q^{m-1}$. Thus its product remains nonzero, and
specialization commutes with taking this first coefficient.
Factors independent of $T$ contribute to $a(q)$. Normalizing the
rest to be monic in $T$ gives the claimed expression.
\end{proof}

\section{Recovering the coordinates from one real root}
\label{alg:recovery}

A collection of equations for the individual coordinates would
leave a matching problem. Even knowing both coordinate projections
of $\{(1,1),(-1,-1)\}$ admits the two additional pairs $(1,-1)$
and $(-1,1)$ if the projections are combined independently. Rational
univariate representations address this issue by expressing several
coordinates in terms of a common scalar parameter
\cite{alg:rouillier}. Finding and certifying a linear form separating
all the solutions is an important step in that setting
\cite{alg:demin}. Here a different choice of specialization is
allowed for each desired tuple. A bounded search suffices because
a single variable $q$ records the whole linear form.

\subsection{Local recovery for a polynomial root}

We state the argument with a general degree bound in order to use
it again for the Gram matrix. Write $\deg_w$ for weighted degree
with weights $1,w$ on $q,T$ respectively.

\begin{lemma}\label{alg:recover}
Let $w,E$ be positive integers, $P\in\Q[q,T]$ nonzero and
$\deg_w P\le wE$. Suppose $h\in\R[q]$ has degree at most $w$ and
$P(q,h(q))=0$. There are integers
\[
 0\le a\le w(E-1),\qquad 0\le r<E
\]
such that $b=h(a)$ is a simple real root of
$B(a,T)$ for $B=\partial_T^rP$. For this choice the coefficients
of $h(a+u)$ are precisely $b_0=b$ and
\[
 b_k=-\frac{[u^k]B\big(a+u,\sum_{j<k}b_j u^j\big)}
                  {\partial_T B(a,b)},\qquad 1\le k\le w.
\]
The field generated over $\Q$ by all coefficients of $h$ is
$\Q(b)$, of degree at most $E-r$.
\end{lemma}

\begin{proof}
Divide in $\R[q][T]$ by the monic polynomial $T-h(q)$. The
remainder is the given zero evaluation. Repeated division gives
\[
 P=(T-h(q))^j R(q,T),\qquad R(q,h(q))\ne0,\quad 1\le j\le E.
\]
The bound on $j$ follows from $\deg_T P\le E$. Weighted degrees
add under multiplication because the top weighted homogeneous
parts multiply to a nonzero polynomial. Since $T-h$ has weight
exactly $w$, we have $\deg_w R\le w(E-j)$. Substitution of $h$
for $T$ increases the ordinary $q$-degree of each monomial by at
most $w$ times its $T$-exponent. Hence
\[
             \deg_q R(q,h(q))\le w(E-j).
\]
The nonzero polynomial on the left cannot vanish at all
$w(E-1)+1$ proposed integers. At a choice with $R(a,h(a))\ne0$
the specialized multiplicity is exactly $j$, even if the degree
in $T$ drops elsewhere in the polynomial. Set $r=j-1$. Then
\[
 B(a,b)=0,\qquad \partial_T B(a,b)=j!\,R(a,b)\ne0.
\]
Also $B(q,h(q))=0$ identically, because at least one factor
$T-h(q)$ survives each term of this differentiation.

For $k\ge1$ put $S(u)=\sum_{j<k}b_j u^j$. Expanding any monomial
in $B$ by the binomial theorem gives
\[
 B(a+u,S(u)+v u^k)
 \equiv B(a+u,S(u))+v u^k\,\partial_T B(a,b)
                       \pmod{u^{k+1}}.
\]
Indeed $2k\ge k+1$ eliminates terms with two or more corrections,
and the linear term only uses the constant coefficient of the
derivative. Thus exactly one $v$ cancels the coefficient of $u^k$
without disturbing the lower coefficients. The exact root $h(a+u)$
must realize that choice at every step. After $w$ steps the degree
bound on $h$ leaves no further coefficients. This is the elementary
finite form of simple-root lifting \cite{alg:hensel}.

All operations lie in $\Q(b)$, including the translation from
$u$ to $q-a$. Conversely, evaluating $h$ at the integer $a$ gives
$b$ in its coefficient field. Simplicity ensures $B(a,T)$ is a
nonzero rational polynomial, of degree at most $E-r$, so it
bounds the degree of $b$.
\end{proof}

For the packing determinant use $w=m-1$, $E=D$ and
$h(q)=h_q(x^*)$ in Lemma~\ref{alg:recover}. Its range of $a$ is
contained in the range of the formula. Written without a change of
polynomial basis, the final coefficient extraction reads
\[
 x_i^*=\sum_{j=i-1}^{m-1}
                 \binom{j}{i-1}(-a)^{j-i+1}b_j,
                    \qquad 1\le i\le m .
\]
The actual limit $x^*$ therefore occurs on the list, in a single
real number field of degree at most $D$. This reasoning also proves
that \emph{every} listed tuple has coordinates in a field of degree
at most $D$, since every accepted simple root allows the same
rational operations. Only for the specified choices of $a,r,b$ do
we deduce from the argument that the tuple equals the desired
limit. Different tuples can generate different fields.

\subsection{Two small calculations}

\begin{example}[A collision and a repeated factor]
Take $w=2$, $E=3$ and
\[
 h(q)=2-3q+q^2,\qquad
 P(q,T)=(T-h(q))^2(T-2-q).
\]
At $a=0$ the two distinct polynomial roots agree. Differentiating
once still leaves a double root there. At $a=1$ the desired root
is zero, and for $B=\partial_T P$ one obtains
\[
 \partial_T B(1,0)=-6,\qquad
 B(1+u,0)=-6u+O(u^2),\qquad
 B(1+u,-u)=6u^2+O(u^3).
\]
Here the order symbols denote divisibility by the indicated powers
of $u$. The two corrections are $-1$ and $1$. Translating
$-u+u^2$ back gives the three coefficients $(2,-3,1)$.
At the collision itself, differentiating twice yields
$\partial_T^2P=6T-4h(q)-2(2+q)$. This gives a simple root whose
lift is $(2h(q)+2+q)/3$, different from both desired polynomial
factors. An unrestricted derivative search genuinely can add tuples.
\end{example}

\begin{example}[A simple root whose truncation is inexact]
Even a completely split polynomial can acquire nonlinear algebraic
branches upon differentiation. Let
\[
 P=T(T-1)(T-q),\qquad \partial_T P=3T^2-2(1+q)T+q.
\]
At $q=0$ the derivative has a simple root $2/3$. Following it to
first order gives $2/3+q/6$. Substituting this truncation into
$\partial_T P$ gives $-q^2/4$. The truncation is a legitimate
entry for the rule with $w=1$, although the identity fails beyond
the required order. These calculations concern the algebraic rule
alone and make no assertion that either example is a packing
determinant.
\end{example}

\subsection{An alternative with one univariate polynomial per graph}
\label{alg:smaller}

The simplicity test in the original formula is local to one root.
If additional polynomial arithmetic is available, the complete
splitting of Proposition~\ref{alg:split} leads to a shorter list.

\begin{corollary}\label{alg:one}
There is a variant of the formula which takes real roots of at
most one nonconstant univariate polynomial per graph and produces
at most $D$ tuples per graph. It retains every real finite limit
of the stationary system for that graph.
\end{corollary}

\begin{proof}
View $P_G$ as a polynomial in $T$ over $\Q(q)$. A graph with
$\deg_T P_G=0$ can be skipped by Proposition~\ref{alg:limits}.
For all others form the monic squarefree part $S$ by dividing
$P_G$ by its greatest common divisor with $\partial_T P_G$ and
normalizing the leading coefficient. This can be done using
polynomial division over $\Q(q)$. By Proposition~\ref{alg:split},
over $\C(q)$ the result is
\[
                S(q,T)=\prod_{i=1}^s(T-h_i(q)),
\]
where the $h_i$ are distinct polynomials in $\C[q]$ of degree
at most $m-1$, and $1\le s\le D$. In particular $S$ belongs to
$\Q[q,T]$. Indeed each coefficient is a rational function over
$\Q$ which is also a polynomial over $\C$, so polynomial division
over $\Q$ leaves zero remainder.

The discriminant in $T$ is the nonzero polynomial
\[
 \prod_{i<j}(h_i(q)-h_j(q))^2
\]
of degree at most $(m-1)s(s-1)$. Test integers from zero through
this bound until $S(a,T)$ is squarefree. Each test requires only
a univariate gcd with its derivative. At the selected $a$ all
$h_i(a)$ are distinct. If $h_i(a)$ is real, the conjugate
polynomial $\overline{h_i}$ has that same value and is another
factor root since $S$ has rational coefficients. Distinctness
forces $\overline{h_i}=h_i$. Thus the real roots at this single
specialization correspond precisely to the real polynomial
roots in the product.

Clear constant denominators to obtain an integer polynomial for
the univariate root operation. Apply the recursion with $B=S$
at each real root, using the bivariate $S$ for the corrections.
The proof of Lemma~\ref{alg:recover} recovers all coefficients of
each such $h_i$. By Proposition~\ref{alg:limits} this includes
those of every real finite limit. There are at most $s$ outputs,
as claimed.
\end{proof}

This variant removes the additional branches arising from
differentiation in the two examples. It still allows roots from
a stationary system unrelated to an optimum. The same score
applies without change. The reduction concerns the number of
univariate root operations and output tuples. It requires extra
work with polynomials in two variables, and the original
construction avoids this greatest common divisor computation.

\section{Reflections and the field of the Gram matrix}
\label{alg:reflection}

The coordinates in the determinant depend on a frame. Distances
depend only on the Gram matrix, and this allows a smaller bound.
We give two ways to use the reflections. Counting roots explains
the factor of four in the full determinant. Restricting the
monomials gives a somewhat stronger bound and a separate determinant
for the cosine alone.

\subsection{Counting the reflected limits}

For $N\ge4$ every optimum spans $\R^3$ as a linear space. Indeed
a configuration in a proper linear subspace lies on a great circle,
where one of the $N$ gaps has length at most $2\pi/N$. For $N=4$
the regular tetrahedron has inner products $-1/3$, giving least
angle greater than $\pi/2$. For $N\ge5$ put the two poles together
with a regular equatorial $(N-2)$-gon. Its least angle is
$\min\{\pi/2,2\pi/(N-2)\}>2\pi/N$.

Write $p_i=(u_i,v_i,w_i)$ with $u_1=v_1=v_2=0$ and $w_1=1$.
Independently changing the signs of the entire $u$ and $v$ columns
preserves $W_G$ and the chosen frame conditions. These maps are
orthogonal on the free variables, so they preserve the zero set
of the gradient at each $e$. Apply them to the sequence that
produced $x^*$. Because the limiting configuration spans $\R^3$,
neither column vanishes, and we obtain four distinct limits for
the same labelled graph.

Let $H$ be the field generated by all entries of the limiting Gram
matrix, and let $K=\Q(x_1^*,\ldots,x_m^*)$. Since $K$ is a number
field, each embedding of $H$ into $\C$ extends to one of $K$.
Explicitly, one can adjoin the generators successively and at each
step choose a complex root of the transported minimal polynomial.
Apply the extension to the four polynomial identities in
Proposition~\ref{alg:limits}. It preserves their distinctness and
fixes $P_G$. The resulting four polynomial roots all encode the
same image of the Gram matrix, using the bilinear dot product over
$\C$. Two different embeddings of $H$ disagree on a Gram entry,
so their respective sets of four roots are disjoint. Separability
in characteristic zero now gives
\[
              4[H:\Q]\le \deg_T P_G\le D.
\]
In particular $c_*=p_1\cdot p_2$ at the limit has degree at most
$\lfloor D/4\rfloor$. This count does not assume that either
reflection acts by a field automorphism.

\subsection{Restricting the monomials}

Symmetry can also reduce a matrix before its determinant is
formed. A general account of block decompositions for finite
symmetries in polynomial optimization is given by Gatermann and
Parrilo \cite{alg:gp}. Here the two commuting sign changes allow
us to specify the block by parity alone.

\begin{theorem}\label{alg:gram}
For $N\ge4$ define
\[
 K_N=3^{N-1}\frac{3^{N-1}-1}{2}\frac{3^{N-2}-1}{2}.
\]
For the optimal limit selected above,
\[
 [H:\Q]\le K_N,\qquad [K:\Q]\le 4K_N<D.
\]
For the corresponding graph $G$, a determinant with entries in
$\mathbb Z[e,T]$ gives, by taking its first nonzero coefficient in
$e$, a nonzero univariate integer polynomial of degree at most
$K_N$ vanishing at $c_*$. The degree bound $K_N$ also applies
to the univariate root needed to recover all the Gram entries
simultaneously.
\end{theorem}

\begin{proof}
Partition the free variables into the three columns $u,v,w$, with
$N-1,N-2,N-1$ variables respectively. Keep only the monomials of
total degree at most $2m+1$ whose degrees in the $u$ and $v$ blocks
are both odd. Use this same set for rows and columns, and denote
its size by $L'$. Within a block of length $l$ there are
$(3^l-1)/2$ standard exponent vectors with odd sum. Indeed the
difference between the even and odd counts is $(1-1+1)^l=1$.
There are consequently exactly $K_N$ standard indices remaining.

Let $J(q,x)$ be any integer polynomial invariant under both sign
changes and of degree at most two in $x$. Use the standard rows
$(T-J(q,x))x^\alpha$, and keep the usual gradient rule for
nonstandard rows. We check that the indicated column set suffices.
Every retained standard monomial has total degree at most $2m-2$,
since each of the two odd blocks falls at least one short of its
even maximum. Thus the degree after multiplication by $J$ is at
most $2m$. Invariance preserves parity. On a nonstandard row the
derivative $g_i$ transforms under each sign change by the same
sign as $x_i$, by differentiation of the invariant polynomial
$W_G$. Division of $x^\alpha$ by $x_i^3$ changes the parity by
exactly this sign, so multiplication by $g_i$ restores the
required parity. The original degree bound on that row still
applies.

The coefficient of $e^{2(L'-K_N)}T^{K_N}$ in this determinant is
$4^{L'-K_N}$ by the same diagonal choices. The restricted monomial
column now lacks a constant entry, so its nonvanishing needs a
separate check. At the limit $u_2\ne0$ since the marked contact
angle lies strictly between zero and $\pi$. Some $v_j\ne0$ by
spanning. The retained monomial $u_2v_j$ therefore has nonzero
evaluation along the whole tail of the convergent sequence.
Exactly as in Proposition~\ref{alg:limits}, the lowest nonzero
coefficient in $e$ vanishes at $T=J(q,x^*)$. With $J=z$ this
proves the univariate assertion directly.

For simultaneous recovery order the $M=\binom N2$ unordered pairs
as $(i_\ell,j_\ell)$, $1\le\ell\le M$, and take
\[
 J(q,x)=\sum_{\ell=1}^{M}q^{\ell-1}c_{i_\ell j_\ell}(x).
\]
Each summand has the required invariance. With weight $M-1$ on
$T$ and one on $q$ the restricted determinant has weight at most
$(M-1)K_N$. Lemma~\ref{alg:recover} with $w=M-1$, $E=K_N$ shows
that the coefficient field of $J(q,x^*)$ has degree at most
$K_N$. This is precisely $H$, since the diagonal entries of the
limiting Gram matrix are all one.

Finally write $\gamma_{ij}$ for those Gram entries, and in the
remaining formulas evaluate the coordinates at the limit. We have
\[
 w_i=\gamma_{1i},\qquad u_2^2=1-w_2^2,\qquad
 u_i=\frac{\gamma_{2i}-w_2w_i}{u_2}.
\]
In particular every product $u_i u_k$ lies in $H$. For the index
$j$ with $v_j\ne0$ we have
\[
 v_j^2=1-w_j^2-u_j^2\in H,\qquad
 v_i=\frac{\gamma_{ij}-w_iw_j-u_i u_j}{v_j}.
\]
Thus $K=H(u_2,v_j)$ is obtained by adjoining two square roots of
elements of $H$. This proves $[K:H]\le4$, and the strict inequality
$4K_N<3^m$ follows by expanding the three block sizes.
\end{proof}

The polynomial for $c_*$ in Theorem~\ref{alg:gram} can have
additional real roots. A degree bound on the value does not supply
a rule for selecting it from these roots. The original list retains
coordinates precisely so that the objective can be evaluated on a
whole tuple.

\section{Scoring the list and completing the formula}\label{sec:score}

The recovery process deliberately generates too many tuples. They need a comparison valid even when they violate the defining equations of the packing problem. For each $p_i$ let $u_i$ be any nearest point on $S^2$. This gives $u_i=p_i/\|p_i\|$ for $p_i\ne0$. At zero every unit vector is nearest. Put $\epsilon_i=|\|p_i\|-1|$. In every case $\|p_i-u_i\|=\epsilon_i$.

\begin{lemma}[Radial comparison]\label{lem:radial}
Write $U=(u_1,\dots,u_N)$, $\delta(U)=\min_{i<j}\|u_i-u_j\|$ and $\epsilon=\max_i\epsilon_i$. For every real tuple,
\[
 \delta(U)-4\epsilon\ \le\ s(P)\ \le\ \delta(U)\ \le\ \Delta_N .
\]
\end{lemma}
\begin{proof}
The broken segment from $p_i$ through $u_i,u_j$ to $p_j$ bounds the original distance from above. Traversing the displacements the other way gives the reverse inequality. Explicitly,
\[
 \|u_i-u_j\|-2(\epsilon_i+\epsilon_j)
 \ \le\ \|p_i-p_j\|-\epsilon_i-\epsilon_j\ \le\ \|u_i-u_j\|.
\]
Taking minima proves both comparisons, and the definition of $\Delta_N$ gives the last.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.32, every node/.style={font=\small}]
\draw[gray!50] (0,0) circle (1.38);
\fill[ink] (0,0) circle (1.4pt) node[below] {$0$};
\coordinate (a) at (135:1.38);\coordinate (b) at (22:1.38);
\coordinate (p) at (135:2.35);\coordinate (q) at (22:2.35);
\draw[gray!55,dashed] (a)--(0,0)--(b);
\draw[pine,very thick] (a)--node[below,sloped,fill=white,inner sep=1pt] {$\|u_i-u_j\|$} (b);
\draw[ink,thick] (p)--node[above,sloped] {$\|p_i-p_j\|$} (q);
\draw[rust,very thick] (p)--node[below left] {$\epsilon_i$} (a);
\draw[rust,very thick] (b)--node[below right] {$\epsilon_j$} (q);
\fill[pine] (a) circle (2pt) node[below left] {$u_i$};
\fill[pine] (b) circle (2pt) node[below left] {$u_j$};
\fill[ink] (p) circle (2pt) node[above left] {$p_i$};
\fill[ink] (q) circle (2pt) node[above right] {$p_j$};
\end{tikzpicture}
\caption{A plane through the origin and two unnormalized entries. Subtracting both radial displacements from the upper segment gives a lower bound for the chord of the projected pair. The same inequality holds for inward displacements.}
\end{figure}

\begin{proof}[Proof of the value and witness assertions of Theorem~\ref{thm:formula}]
Proposition~\ref{geo:stationary} gives a graph and a sequence with a finite optimal limit $x^*$. By Proposition~\ref{alg:limits} the corresponding polynomial vanishes along $T=h_q(x^*)$. Lemma~\ref{alg:recover} supplies a choice of $a,r,b$ whose tuple is exactly this limit. In particular the list is nonempty, and on that tuple the score is $\Delta_N$. Lemma~\ref{lem:radial} bounds every score by $\Delta_N$. This proves equality of the finite maximum with $\Delta_N$ and justifies applying the principal inverse sine to half of it. Individual scores can be negative and need never be passed to the inverse sine. At every maximizer the projected tuple has minimum chord $\Delta_N$. The common field assertion follows from the same recovery argument. We establish the remaining size estimates below.
\end{proof}

\subsection{What equality forces}
A zero vector in the input makes the score nonpositive. Indeed for any partner of length $r$ its pair term is $r-1-|r-1|\le0$. Thus every maximizing tuple here admits a unique radial projection, although the uniform comparison did not need this fact.

Suppose $N\ge3$ and $s(P)=\Delta_N$. Every contact $ij$ of $U$ has $0<\|u_i-u_j\|=\Delta_N<2$. The upper pair inequality in Lemma~\ref{lem:radial} must be an equality there. Equality in the Euclidean triangle inequality along the broken segment forces every nonzero step to have the direction of the chord. A nonzero radial step would then make $u_i,u_j$ collinear with the origin, impossible at this length. Hence $\epsilon_i=\epsilon_j=0$. Every vertex incident to a projected contact was already on the sphere. This argument makes no assertion about vertices isolated in the projected contact graph.

The score also controls the effect of coordinate error. If $\max_i\|p_i-p'_i\|\le h$, each distance changes by at most $2h$ and each radial error by at most $h$. Therefore $|s(P)-s(P')|\le4h$. If one approximates every entry of a complete list to that accuracy, the maxima of the two score lists differ by at most $4h$. Approximating only some entries gives a lower estimate after subtracting $4h$. The missing candidates preclude the corresponding upper estimate.

\section{Formula size and exact arithmetic}\label{sec:size}

A graph gives at most $((m-1)D+1)D^2$ tuples, since each of the $D$ derivatives gives at most $D$ simple real roots at each specialization. The planar enumeration of Proposition~\ref{geo:count} has fewer than $2^{13N}$ descriptions. Also $L\le 2^{3m+1}$ by the binomial theorem. These estimates bound the list length and the order of every determinant singly exponentially in $N$.

For integer polynomials let $|f|_1$ denote the sum of absolute coefficient values. It is submultiplicative. Each individual squared residual in~\eqref{eq:W} involves a bounded number of terms of bounded size and degree, and there are $O(N)$ such residuals for a planar graph. The same reasoning applies after differentiation. Even the sum of the norms in any one row of~\eqref{eq:matrix} is polynomial in $N$. The permutation expansion consequently gives
\[
 |A_G|_1\le L!\,(C N^{C})^L
\]
for an absolute $C$. In particular every coefficient has $O(L\log(L+2))$ bits. The degrees in $(e,q,T)$ are bounded separately by $(2L,(m-1)D,D)$. Taking the initial coefficient cannot increase the norm. Differentiating at most $D$ times contributes a factor at most $D^D$, and substituting $a$ contributes at most $\max(1,(m-1)D)^{(m-1)D}$. Thus the polynomials in the root steps need at most
\[
 O\bigl(L\log(L+2)+mD\log(mD+2)\bigr)
\]
bits per coefficient. This completes the size assertions in Theorem~\ref{thm:formula}.

The permutation expansion is useful for an estimate only. The actual integer polynomial can be constructed by interpolation on a rectangular grid of consecutive integers in the three parameters, with one more node than each degree bound. There are $2^{O(N)}$ nodes because there are just three parameters. At each node use exact rational elimination with row exchanges. The intermediate Schur complement entries are ratios of minors, by the bordered determinant identity for a nonsingular pivot block. Bounding the minors by the same permutation estimate with the node sizes included proves a polynomial bit bound in $L,m,D$ for reduced rational entries. A zero pivot column in a remaining square block gives determinant zero. Univariate interpolation in each direction has the same type of bound, either by the explicit Lagrange formula or by minors of Vandermonde matrices. This avoids a factorial-time expansion.

\subsection{An implementation using sign tests}
There is an alternative to comparing radical scores when an exact algebraic representation of the output is desired. It avoids building a compositum of exponentially many unrelated fields.

\begin{proposition}\label{prop:bit}
A deterministic implementation can return a univariate real algebraic representation of $c_*$ and of one optimal tuple in $2^{O(N)}$ bit operations, with $N$ measured by its value. The output angle may be represented by $\arccos(c_*)$.
\end{proposition}
\begin{proof}
Use the same list, keeping only tuples that satisfy all norm equalities and $c_{ij}\le z$ for every pair. On the remaining list minimize $z$. This version uses feasibility tests. It works because $z=c_{12}$ and the list contains an optimal unit tuple marked at a nearest pair. It suffices to bound the arithmetic used by these tests and by the final comparisons.

For one choice of $G,a,r$ expand $B(a+u,v+w)=\sum C_{ij}(v)u^iw^j$ and set $J(v)=C_{01}(v)$. All $C_{ij}$ are integer polynomials of degree at most $D$ with coefficient bit lengths bounded by a polynomial in $L,m,D$. This follows by binomial expansion of both arguments. At a simple root $b$, $J(b)\ne0$. The recurrence~\eqref{eq:jet} has the form
\[
 b_k=P_k(b)/J(b)^{2k-1}\qquad (k\ge1)
\]
for integer polynomials $P_k$. Indeed a contributing term with $j$ positive indices $k_1,\ldots,k_j$ summing to $k-i$ uses denominator exponent $1+2(k-i)-j$ after division by $J$. Apart from the excluded linear term $(i,j)=(0,1)$, one has $2i+j\ge2$ for every contributing term. This proves the asserted common denominator by induction, including the term $(k,0)$.

For explicit growth control, expand the recursion as ordered trees whose vertices are terms $C_{ij}$ with $j$ children. The sum of the $i$ labels is $k$. A leaf or a one-child vertex has $i\ge1$, and the number of vertices with at least two children is at most the number of leaves minus one. Thus at most $2k-1$ vertices occur. The product attached to a tree contains one $C_{ij}$ and one division by $J$ at each vertex. Clearing to the displayed denominator gives degree at most $(2k-1)D$. The number of tree shapes is at most $\sum_{v=1}^{2k-1}4^v$, and distributing the $i$ labels costs at most $2^{3k}$ by weak compositions. Submultiplicativity of $|\cdot|_1$ now bounds the bit length by a polynomial in $L,m,D$. The polynomials may be formed by this tree expansion since $k<m=O(N)$.

Consequently coordinates are rational functions of one isolated real root with singly exponential degrees and bit lengths. The norm and contact tests reduce to signs of integer polynomials at that root by clearing squared denominators. We use the standard polynomial bit complexity of univariate square-free decomposition, real-root isolation and sign determination \cite{bpr,sagraloff}. Common roots can first be identified by gcd, and the distinct real roots of the square-free part of a product can be isolated together. This orders the zeros of the test polynomial relative to the specified root and gives its sign there.

To compare candidates from different polynomials, represent each value $z=P(b)/Q(b)$ by a polynomial in $Z$ and an isolating interval. Let $f$ be the square-free part of the defining polynomial for $b$, divided by its gcd with $Q$. Then
\[
 R(Z)=\operatorname{Res}_v(f(v),Q(v)Z-P(v))
\]
is nonzero and annihilates $z$, since no root of $f$ kills $Q$. Its degree and bit length are bounded by the Sylvester determinant estimate. Isolate its distinct real roots and identify the correct one by testing rational interval endpoints against $P(b)/Q(b)$ using the same sign procedure. Isolate the roots of the product of two such output polynomials to compare values, including ties. Only the winning representation needs to be retained between comparisons. All these operations cost a polynomial in singly exponential parameters, repeated singly exponentially many times.
\end{proof}

The procedure gives an exact algebraic output with a symbolic final inverse cosine. A complexity bound for printing a decimal angle would also require a requested precision. Even at $N=4$, the displayed determinant has more than a million rows. The estimate is intended to make the dependence on $N$ explicit.

\subsection{Deciding equality at a proposed angle}\label{sec:threshold}

An exact value formula should settle a comparison even when the proposed
bound is sharp. For example, a sequence of increasingly accurate estimates
of $d_N$ need never decide whether the angle is exactly $\pi/3$. We give
a separate arithmetic certificate for comparisons. Its input is the
cardinality together with a proposed cosine $c\in[-1,1]$. Assume the latter
is real algebraic, specified by a polynomial and an isolating interval.
The output is one of the three signs of $c-c_*$. The certificate avoids
numerical tolerance choices. It is independent of the stress argument
that follows.

\begin{proposition}\label{prop:comparison}
For $N\ge3$, the two decisions $c_*\le c$ and $c_*<c$ can be made by
computing signatures of explicit symmetric matrices over $\Q(c)$.
In particular the test needs no supplied candidate packing.
\end{proposition}
\begin{proof}
Use every branch $G,a,r$ in Section~\ref{sec:list}. Form
$f(T)=B(a,T)$ and discard constant polynomials, including zero. Replace
$f$ by its squarefree part divided by the gcd of that part with the
\emph{original} derivative $\partial_TB(a,T)$. This leaves exactly the
simple roots of the original polynomial. Normalize to monic form, skip
a constant result and call the result $F$. In the algebra
\[
                 E=\Q(c)[T]/(F)
\]
the class of $\partial_TB(a,T)$ has an inverse by the Euclidean algorithm.
Thus \eqref{eq:jet} and \eqref{eq:readout} give all entries of $P$ in $E$,
without choosing a real embedding for the root $T$.

At each real root we want to test the following conditions, with the last
one read first weakly and then strictly,
\[
 \|p_i\|^2-1=0\ (2\le i\le N),\qquad
 z-c_{ij}\ge0\ (i<j),\qquad c-z\ge0 .
\]
Here the squared norms are polynomial dot products, including before
evaluation. The first two groups make $z$ the actual maximum pairwise
inner product of the displayed unit tuple since $c_{12}=z$.
Consequently a successful weak test implies $c_*\le c$, and a successful
strict test implies $c_*<c$. Conversely the marked optimum from
Proposition~\ref{geo:stationary} and Lemma~\ref{alg:recover} survives
the simple-root restriction on at least one branch. It passes each test
whenever the corresponding comparison holds.

For completeness take $h\in E$ and form the symmetric matrix in the
power basis $1,T,\ldots,T^{\deg F-1}$ of the trace pairing
\[
     (u,v)\longmapsto\operatorname{Tr}_{E/\Q(c)}(huv).
\]
The trace here is that of multiplication, so reduction modulo $F$
specifies the entries. Its signature in the given real embedding of
$\Q(c)$ is the sum of $\operatorname{sign}h(b)$ over the real roots
$b$ of $F$. Indeed after extension to $\R$ the algebra splits into
one copy of $\R$ per real root and one copy of $\C$ per conjugate
pair, by squarefreeness and the Chinese remainder theorem. A real
factor contributes the asserted sign. On a complex factor the quadratic
form is $2\operatorname{Re}(h(b)u^2)$, which vanishes or has one
eigenvalue of either sign. This is the trace-form method of real root
counting \cite{bpr}.

For $s\in\{-1,0,1\}$ the indicators for equality to zero,
nonnegativity and strict positivity are respectively
\[
             1-s^2,\qquad 1+(s-s^2)/2,\qquad (s+s^2)/2 .
\]
Substitute the signs of the test elements and multiply the required
indicators. On expansion each monomial of signs is the sign of the
corresponding product in $E$, with the empty product equal to one.
Summing over real roots now reduces the conjunction to a rational
linear combination of signatures. It counts the successful roots
on the branch exactly. Sum over branches and test for positivity.
Repeated descriptions of a tuple affect this integer but preserve
its positivity. Finally signatures can be obtained by symmetric
elimination and sign tests in the given ordered number field.
For instance, if a nonzero symmetric matrix has zero diagonal, adding
two basis vectors joined by a nonzero entry produces a nonzero
diagonal pivot.
\end{proof}

If the weak test succeeds and the strict one fails, the proposed
angle $\arccos c$ is optimal. If both succeed, a larger angle is
attainable. If both fail, even the proposed angle is unattainable.
The reversal of order comes from the decreasing cosine on $[0,\pi]$.
For a concrete check, at $N=12$ and $c=1/\sqrt5$ the two outcomes
must be success and failure by Proposition~\ref{histIcosResult}.
This check uses the independent geometric proof there. The direct
indicator expansion may use exponentially many terms in the
\emph{number of pairs}. Proposition~\ref{prop:bit} remains the
appropriate bound for the more economical implementation.
 
\section{A positive stress on the optimal contacts}\label{sec:stress}

We now prove Theorem~\ref{thm:degree}. Throughout this proof let $c=c_*$ and $\theta=d_N$. For $N=2$ the cosine is rational. For $N\ge3$ fix \emph{any} optimal configuration, so $0<\theta<\pi$. We use its actual contact graph. Only this section and the subsequent degree count use the letters $k,s,r,d$ for graph sizes and dimensions. In particular $s$ here is an integer, distinct from the function $s(P)$ of~\eqref{eq:score}.

\subsection{Choosing a dependence with smallest support}
At $P$ regard the differentials of $p_i\cdot p_j$ on the product of spheres as vectors in the dual of its tangent space. The origin belongs to the convex hull of these vectors for contact pairs. Otherwise strict separation from a compact convex set gives a tangent vector on which every contact differential is negative. A curve realizing this velocity is obtained by adding the velocity times a small parameter and normalizing each point. Every contact decreases strictly for sufficiently small positive parameter, and all noncontacts remain below $c$ by the finitely many strict slacks. This contradicts optimality.

Choose a convex representation of zero using the fewest edges. Let $E_0$ be its support. Its coefficients are positive, with
\begin{equation}\label{eq:positive}
 \sum_{ij\in E_0}\lambda_{ij}=1,\qquad
 \sum_{j:ij\in E_0}\lambda_{ij}(p_j-cp_i)=0\quad\text{at every }i .
\end{equation}
Indeed the component of a contact differential at $p_i$ acts by the tangential projection of $p_j$. Equation~\eqref{eq:positive} is an equilibrium condition of the kind used for contact frameworks \cite{histMT14,histRigidity,kkls,bbk}. Unlike the signed weights from Proposition~\ref{geo:stress}, these weights are positive throughout their support. Their existence requires no choice of a marked pair.

\begin{lemma}\label{lem:minimal}
The vector space of signed weights satisfying the homogeneous balance equations on $E_0$ has dimension one. The graph on its used vertices is connected and has minimum degree at least two.
\end{lemma}
\begin{proof}
From a second independent solution subtract its coefficient sum times $\lambda$. The result $\mu$ would be nonzero and have sum zero, hence have both signs. The positive scalar $\tau=\min_{\mu_e<0}\lambda_e/(-\mu_e)$ would give a nonnegative solution $\lambda+\tau\mu$ of sum one with smaller support. Disconnected components would separately support independent solutions by restriction. A vertex of degree one would have a single nonzero summand of length $\lambda_{ij}\sin\theta$ in its equation.
\end{proof}

The statement is about weights. It gives no rank assumption on infinitesimal motions of the framework. Unused points, including points supporting other contacts, may be discarded in this degree argument. We already know the value is attained and need an algebraic constraint on that value.

\subsection{Propagation along a chain}
At a degree-two vertex the two tangential vectors have the same nonzero norm. Balance with positive coefficients forces the two weights to agree and the vectors to be opposite. Along a chain indexed locally by $0,1,\dots,\ell$ one obtains
\begin{equation}\label{eq:rec}
 p_{j+1}=2c p_j-p_{j-1},\qquad
 p_j=\cos(j\theta)p_0+\sin(j\theta)\frac{p_1-cp_0}{\sin\theta}.
\end{equation}
The second formula has the correct initial values and satisfies the recurrence by trigonometric addition. Define the integer Chebyshev polynomials by $T_0=1$, $T_1(X)=X$ and $T_{j+1}=2XT_j-T_{j-1}$. Induction gives $T_j(\cos t)=\cos(jt)$, and differentiation gives
\begin{equation}\label{eq:cheb}
 T'_\ell(c)=\ell\frac{\sin(\ell\theta)}{\sin\theta}.
\end{equation}
The explicit derivative will prevent the parameter from becoming a free variable in the incidence equations.

If every used vertex has degree two, the graph is a cycle of length $\ell\le N$. Closure implies $T_\ell(c)=1$, giving degree at most $\ell$. Otherwise retain the $k$ vertices of degree at least three and contract the maximal chains with degree-two interior. An edge directly between two retained vertices counts as length one. Following any chain must reach a retained vertex, since a cycle using only vertices of degree two would be a separate component. Each old edge occurs once and every discarded degree-two vertex occurs once internally.

Write $s$ for the number of contracted edges and $\ell_e$ for their lengths. The resulting graph is initially a multigraph. A chain has length at most $N$ even if its endpoints agree. If $\sin(\ell_e\theta)=0$ for any $e$, then $T_{\ell_e}(c)=\pm1$ gives degree at most $N$. This covers loops by~\eqref{eq:rec}. From now on the contracted graph is loopless, and parallel edges are counted with multiplicity. In particular the two endpoints of every contracted edge are linearly independent.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92, every node/.style={font=\small}]
\foreach \i in {0,1,2,3,4} {
 \coordinate (p\i) at ({-2.35+1.05*\i},{1.25-0.20*(\i-2)^2});
}
\draw[thick,pine] (p0)--(p1)--(p2)--(p3)--(p4);
\foreach \i in {1,2,3}{\fill[pine] (p\i) circle (2pt) node[above=3pt] {$p_{\i}$};}
\foreach \i in {0,4}{\fill[ink] (p\i) circle (3pt) node[below=3pt] {$p_{\i}$};}
\draw[->,ink,thick] (2.45,.65)--(3.65,.65);
\draw[very thick,rust] (4.3,.65)--node[above=3pt] {$T_4(c)$} node[below=3pt] {$\beta_e$} (7.6,.65);
\fill[ink] (4.3,.65) circle (3pt) node[below=3pt] {$p_0$};
\fill[ink] (7.6,.65) circle (3pt) node[below=3pt] {$p_4$};
\node at (-.25,-.38) {four equal weights $\lambda_e$};
\end{tikzpicture}
\caption{Contraction of a chain with three internal vertices. The new constraint records the endpoint inner product. The new weight reproduces the two old endpoint forces and can have either sign.}
\end{figure}

\begin{lemma}[Contracted balance]\label{lem:contract}
Let $\lambda_e$ be the common original weight on chain $e$, and put
$\beta_e=\lambda_e\sin\theta/\sin(\ell_e\theta)$. Then
\begin{align}
 p_i\cdot p_j &=T_{\ell_e}(c) &&(e=ij), \label{eq:edge}\\
 \sum_{e=ij}\beta_e\big(p_j-T_{\ell_e}(c)p_i\big)&=0
                       &&(\text{at each retained }i),\label{eq:balance}\\
 \sum_e\beta_e T'_{\ell_e}(c)&=\sum_e\ell_e\lambda_e=1 .\label{eq:norm}
\end{align}
The signed solution space of~\eqref{eq:balance} at these points still has dimension one.
\end{lemma}
\begin{proof}
Take the dot product of~\eqref{eq:rec} at $j=\ell$ with $p_0$. The perpendicular part of that equation, multiplied by $\beta_e$, is precisely the original force from the first step. Reverse the chain for its other endpoint. This proves the first two assertions. Formula~\eqref{eq:cheb} gives the last identity since each chain accounts for $\ell_e$ edges in the original unit sum.

Conversely any signed solution of the contracted equations extends by assigning the weight $\beta_e\sin(\ell_e\theta)/\sin\theta$ to every edge along chain $e$. Internal points balance by the recurrence and the endpoints balance by the calculation just made. Every original signed solution has constant weight along a chain, since the two fixed tangent vectors at each interior point are opposite. The constructions are inverse linear maps, so Lemma~\ref{lem:minimal} applies.
\end{proof}

\section{Incidence equations without a rigidity hypothesis}\label{sec:incidence}
We use complex algebraic varieties with the bilinear extension of the real dot product. The real packing supplies a point of the equations. Positivity is no longer required after the support and the point have been chosen.

\subsection{A coordinate chart for the points and weights}
Relabel two vertices adjacent in the contracted graph as $1,2$. Apply a common rotation so that $p_1=(0,0,1)$ and $p_2=(u,0,v)$ with $u\ne0$. There are $3k-4$ free point coordinates, collectively denoted by $x$. In this proof $z$ is a \emph{separate} variable for $c$. The point coordinate $v$ could represent $T_\ell(c)$ for a chain of length greater than one.

The point and contact equations are
\begin{align}
 f_i&=(p_i\cdot p_i-1)/2=0 &&(2\le i\le k),\label{eq:normal}\\
 f_e&=p_i\cdot p_j-T_{\ell_e}(z)=0 &&(e=ij).\label{eq:contact}
\end{align}
Fix the scale by dividing all the $\beta_e$ by one chosen nonzero weight so that this weight becomes one. The remaining $b=s-1$ coordinates are called $y$. Under this rescaling the right side of~\eqref{eq:norm} becomes a nonzero constant at the chosen point. We require its nonvanishing and do not impose the old normalization.

Write $R_i=\sum_{e=ij}\beta_e p_j$. At vertex $2$ use the second component of $p_2\times R_2$. At every $i\ge3$ choose an index $h_i$ for which $(p_i)_{h_i}$ is nonzero at the actual tuple and use the other two components of $p_i\times R_i$. Equate these $2k-3$ scalars to zero. Denote the resulting system by
\begin{equation}\label{eq:rows}
 \mathcal E(x,y)=0 .
\end{equation}
We always work near points where the chosen coordinates and $u$ stay nonzero. At $i\ge3$ perpendicularity of the cross product to $p_i$ recovers the omitted component. The component used at vertex $2$ is $R_2\cdot(v,0,-u)$, testing exactly the one tangent direction in the chosen plane.

\begin{lemma}[Rank on the chart]\label{lem:rank}
At the actual tuple the $k-1+s$ differentials of~\eqref{eq:normal}--\eqref{eq:contact} in $(x,z)$ are independent. There are $b$ rows of~\eqref{eq:rows} with invertible derivative matrix in $y$. The equations through those $b$ rows define locally a smooth variety of dimension
\begin{equation}\label{eq:r}
 r=2k-3-b=2k-s-2\ge0.
\end{equation}
Consequently $s\le2k-2$ and $k\ge4$.
\end{lemma}
\begin{proof}
First free the multiplier that was set to one. The resulting homogeneous linear system in $s$ weights says that the combination of edge differentials annihilates all tangent vectors satisfying the frame constraints. It also annihilates infinitesimal rotations since they preserve dot products. Every tangent vector is the sum of a frame tangent and such a rotation. Indeed one prescribes the two tangential components at $p_1$, then a rotation about the third axis can prescribe the suppressed component at $p_2$ because $u\ne0$. This proves equivalence to full signed balance. It holds over the complex numbers by the same linear calculation, or by complexifying at the real point.

The multiplier kernel therefore has dimension one by Lemma~\ref{lem:contract}. Removing the column at a nonzero coordinate of a kernel generator leaves $s-1$ independent columns. This proves the minor assertion. The normal differentials in the $x$ variables are independent since they are nonzero in disjoint blocks. Modulo their span, the edge differentials in $x$ have exactly one relation, with coefficients proportional to the chosen stress. In $(x,z)$ this relation fails because its $z$ component is $-\sum_e\beta_e T'_{\ell_e}(c)\ne0$. No other relation is possible.

The first equations are independent of $y$. Appending the selected $b$ multiplier rows thus preserves full row rank, and the implicit function theorem gives dimension
\[
 (3k-4+1+b)-(k-1+s+b)=2k-s-2 .
\]
The contracted graph has minimum degree three, so $3k\le2s\le4k-4$, forcing $k\ge4$.
\end{proof}

\subsection{Constancy on a component}
Let $V$ be an irreducible component of the full system through the actual tuple, with its reduced structure. Use an open chart containing this tuple where the selected coordinate entries, the multiplier minor, an initial full-rank Jacobian minor from Lemma~\ref{lem:rank}, and
\[
 \sigma=\sum_e\beta_e T'_{\ell_e}(z)
\]
are all nonzero. This chart is dense on $V$. The $b$ normalized multipliers are rational functions of $x$ there by linear elimination.

\begin{proposition}\label{prop:constant}
The function $z$ is constant on $V$, and its value $c$ is algebraic over $\Q$. For each conjugate of $c$ there is a component of the same dimension with that constant value, meeting the same open chart.
\end{proposition}
\begin{proof}
In the function field $\C(V)$ differentiate the equations relative to $\C$. The normals give $p_i\cdot dp_i=0$ and $dp_1=0$. The vector $dp_2$ lies in the span of $(v,0,-u)$ with coefficients in the space of differentials, since $u\ne0$. Equation~\eqref{eq:rows} now gives
\[
 \sigma\,dz=\sum_e\beta_e\,d(p_i\cdot p_j)
           =\sum_i R_i\cdot dp_i=0.
\]
Here $i,j$ in the first sum are the endpoints of $e$. No derivatives of multipliers enter because we combine equations \emph{after} differentiation. Hence $dz=0$.

If $z$ were transcendental over $\C$, include it in a transcendence basis. The derivation on the rational function field sending $z$ to one and the other basis elements to zero extends through a finite separable extension. For an algebraic generator this follows by differentiating its minimal polynomial and dividing by the nonzero derivative. The extended derivation contradicts $dz=0$. This is the characteristic-zero differential criterion for constancy \cite{stacks}. Since $\C$ is algebraically closed, $z$ is constant.

For a direct descent argument observe that every automorphism of $\C$ over $\Q$ permutes the finitely many components of the rational system. The constant therefore has finite orbit. A transcendental element would have infinite orbit. Extend it to a transcendence basis of $\C/\Q$, translate it by arbitrary integers while fixing the other basis elements, and extend the resulting automorphisms to the algebraic closure. This proves algebraicity. Each embedding of $\Q(c)$ into $\C$ similarly extends to an automorphism of $\C$ over $\Q$, first on $\overline{\Q}$ and then using a transcendence basis. The chart conditions have rational coefficients, so each image component meets the chart.
\end{proof}

The proposition concerns entire components. Even when a framework moves on a curve, the scalar parameter can have only one value on the component selected here. This is the reason that an isolated-realization assumption would be unnecessarily restrictive.

\section{Slicing and counting the conjugates}\label{sec:slicing}

\subsection{One slice meeting all the required components}
Put $d=\dim V$. The rank calculation gives $0\le d\le r$. Choose one component for each distinct conjugate of $c$, starting with $V$ and taking images as in Proposition~\ref{prop:constant}. The number of components chosen is exactly $[\Q(c):\Q]$. Counting points on a single component instead would not control this field degree.

\begin{lemma}\label{lem:slice}
There are $d$ individual point coordinates and a common choice of values for them such that the sliced full system has at least one isolated point on each chosen component in the open chart. At each such point the equations~\eqref{eq:normal}, \eqref{eq:contact}, the selected $b$ rows of~\eqref{eq:rows}, and all $d$ slice equations have independent differentials.
\end{lemma}

\begin{proof}
Since $z$ is constant and the $y$ coordinates are rational functions of $x$, the function field of $V$ is generated by the point coordinates over $\C$. Take a maximal algebraically independent subset of these coordinates. It has size $d$ and the function field is finite separable over the rational function field in them. The same coordinate indices work on every chosen image component by transport of polynomial relations.

For each component the projection to the chosen coordinates is dominant with finite generic fibre. One elementary justification for the required generic statement is to take the affine coordinate domain of the component. Every generator is algebraic over the fraction field of the polynomial ring in the chosen coordinates. Clearing the denominators of the monic equations by localizing this polynomial ring at one nonzero element makes the whole algebra finite over the localization. Lying over for integral extensions gives a nonempty fibre over every point of that open set. A finite algebra over $\C$ has finitely many points.

We may remove the other irreducible components, the singular locus of the chosen reduced component and the complement of the specified chart. We also remove the locus where the chosen coordinate differentials have rank less than $d$ on the smooth part. This last locus is proper since a separating transcendence basis gives independent differentials at the generic point \cite{stacks}. Each excluded part has closure of dimension less than $d$, so its projected closure has dimension less than $d$ as well. The usual dimension inequality here follows by inclusion of the function field of the image closure into that of the source on each irreducible piece. Intersecting finitely many nonempty opens of affine $d$-space leaves a common nonempty open. A fibre over it has the required isolated points, since no other component passes through them. If $d=0$, take the empty set of cuts.

At each selected point the initial equations have full rank on the chart. The new differentials are independent on the tangent space of the reduced component and hence on the larger tangent space cut out by the initial equations. This proves the joint independence.
\end{proof}

\subsection{Degree factors in separate groups}
Group the point variables by vertex, with $n_2=2$ and $n_i=3$ for $3\le i\le k$. The multiplier group has dimension $b$ and the scalar group has dimension one. Write $X_2,\ldots,X_k,Y,Z$ for the respective hyperplane classes in the product of the ordinary projective completions of these groups. For convenience $X_1=0$. If $\mathcal N(i)$ is the set of distinct neighbors in the contracted graph, upper bounds on the multidegrees are
\begin{equation}\label{eq:factors}
\begin{array}{ll}
\toprule
 \text{Equation}&\text{Class used for the bound}\\
\midrule
 \text{normal at }i & 2X_i\\
 \text{edge }e=ij & X_i+X_j+\ell_e Z\\
 \text{scalar balance row at }i & Y+\displaystyle\sum_{j\in\{i\}\cup\mathcal N(i)}X_j\\
 \text{coordinate cut at }i & X_i\\
\bottomrule
\end{array}
\end{equation}
For instance a term in a balance row is a component of $\beta_e(p_i\times p_j)$. It has degree at most one in each group because there are no loops. Distinct neighbors suffice even when several terms involve the same neighbor. Homogenizing to the displayed multidegrees may add points at infinity. These will only increase the bound.

For a product $P$ of degree factors let $[\mathcal M]P$ denote the coefficient of the monomial
\[
              \mathcal M=Y^b Z\prod_{i=2}^k X_i^{n_i}.
\]
Let $P_0$ be the product for all normals, all edges, the $b$ selected balance rows and the $d$ cuts, in that order. Write $L_1,\ldots,L_r$ for the factors of the remaining balance rows.

\begin{proposition}[Counting with dependent equations]\label{prop:omit}
With this notation
\begin{equation}\label{eq:omit}
 [\Q(c):\Q]\le
 \sum_{\substack{I\subseteq\{1,\ldots,r\}\\ |I|=r-d}}
             [\mathcal M]\, P_0\prod_{\nu\in I} L_\nu .
\end{equation}
\end{proposition}
\begin{proof}
We recall the intersection calculation explicitly. The Chow ring of the product of projective spaces has the indicated generators with relations $X_i^{n_i+1}=Y^{b+1}=Z^2=0$. The class of a point is $\mathcal M$. Each effective cycle has nonnegative coefficients, as these are degrees obtained by general linear sections in the factors. When an irreducible variety is cut by a hypersurface not containing it, the intersection has pure codimension one if nonempty. The sum of the classes of its distinct components is bounded coefficientwise by the product of the variety class and the hypersurface class. This is the multiprojective B\'ezout formula with the positive intersection multiplicities replaced by one \cite[\S1]{dks}. The same inequality holds if unwanted components are discarded.

Start with the full product and impose the homogenized equations one at a time. Track irreducible components on each branch of the successive intersections. If a hypersurface contains the current component, keep that component unchanged and record no factor. Otherwise take a proper cut, keep the resulting components and record the corresponding factor. A zero equation encountered on a component is always treated as containment. Branches never meeting the affine chart of interest can be dropped.

Each point counted in Lemma~\ref{lem:slice} survives along at least one branch. In the initial part every prefix of the equations has independent differentials at that point. Locally each new equation therefore cuts properly, so the entire factor $P_0$ occurs. There are $r-d$ dimensions left. At the end the point is isolated in the affine chart and hence locally isolated in the projective system. A component through it must then have dimension zero. Precisely $r-d$ of the remaining $r$ steps are proper cuts.

Fix the history of proper cuts among the last $r$ steps. At a recorded step discard branches that would have been contained. At an unrecorded step keep only contained branches. Induction using the coefficientwise inequality above bounds the final sum of point classes by $P_0$ times the recorded factors. Summing over histories may count a point more than once, which is harmless. There is at least one distinct point for each conjugate because their $z$ values differ. This proves~\eqref{eq:omit}.
\end{proof}

The history in this proof may depend on the branch. For example, after the plane equation $ab=0$, the next equation $a=0$ contains one axis and cuts the other. Replacing all remaining equations by a predetermined subset without controlling containment could miss the dimension drops needed on some branches. The sum in~\eqref{eq:omit} accounts for that dependence.

\section{Orientations and the exponential base}\label{sec:orient}
Write $\delta_i$ for each contracted degree counting multiplicity and set
\begin{equation}\label{eq:t}
 t=\sum_{i=1}^k(\delta_i-3)=2s-3k,\qquad H=\sum_e\ell_e .
\end{equation}
Each $\delta_i$ is at least three. The $H-s$ internal chain vertices are distinct, so
\begin{equation}\label{eq:H}
 0\le t,\quad s=(3k+t)/2,\quad r=(k-t)/2-2,\quad
 H\le s+N-k=N+(k+t)/2\le2N .
\end{equation}
We estimate a single summand in~\eqref{eq:omit} and then sum the bounds.

\subsection{The endpoint choices}
The normal factors give $2^{k-1}\prod_{i=2}^k X_i$. Only an edge factor can supply $Z$, and exactly one must do so. Choose the special edge $e_0$ for this purpose, contributing $\ell_{e_0}$. Each remaining edge chooses one endpoint. Orient it toward that endpoint. For an upper bound allow both endpoints even when $X_1=0$, subject to the necessary restrictions below. At a free vertex the normal already consumes one power, so no vertex can receive three edges. The fixed vertex can receive none.

Call vertices of degree three away from both endpoints of $e_0$ eligible, and denote their number by $g$. At most $t$ vertices have degree greater than three, so $g\ge k-t-2$. Orient the $s-1$ edges independently and fairly. At each eligible vertex the probability of avoiding three incoming edges is $7/8$. The following elementary comparison deals with dependence.

\begin{lemma}\label{lem:flags}
The probability that no eligible vertex receives all three edges is at most $(7/8)^g$. If a matching of $h$ edges between eligible vertices is specified, the probability is at most
\[
                       (7/8)^g(48/49)^h .
\]
\end{lemma}
\begin{proof}
Use a flag equal to one for an incoming incidence and zero otherwise. At the two endpoints of an edge the flags are opposite fair bits. The event in question has indicator equal to a product of decreasing functions of the flags at individual vertices. Replace the two flags of one edge by independent fair bits. Conditional on all other flags, the change in the expected product of its two endpoint factors $a,b$ is
\[
 \frac{(a(0)+a(1))(b(0)+b(1))}{4}
   -\frac{a(0)b(1)+a(1)b(0)}2
   =\frac{(a(0)-a(1))(b(0)-b(1))}{4}\ge0.
\]
An ineligible vertex contributes the constant function one. The other factors are nonnegative and unchanged. The flags on distinct edges stay independent as pairs, so replacement can be repeated in any order. Replacing all pairs proves the first bound.

For the second bound leave precisely the matched edge pairs unchanged. Groups consisting of one matched pair of vertices or one unmatched vertex are now independent. A matched pair cannot have both vertices receiving all three edges, because its shared edge has opposite flags. Each individual failure still has probability $1/8$, so the probability of joint success is $1-2/8=3/4$. The ratio to two independent successes is $(3/4)/(7/8)^2=48/49$. This argument also treats parallel edges, since only one of them is kept in the matching.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.02, every node/.style={font=\small}]
\foreach \x/\name in {0/i,2/j}{
  \fill[ink] (\x,0) circle (3pt) node[below=4pt] {$\name$};
}
\draw[very thick,rust] (0,0)--(2,0);
\draw[thick,pine] (-.95,.68)--(0,0)--(-.95,-.68) (2.95,.68)--(2,0)--(2.95,-.68);
\node[above] at (1,.1) {opposite flags};
\draw[gray!60] (3.65,-.8)--(3.65,.8);
\node[anchor=west] at (4,.47) {independent ends\quad $49/64$};
\node[anchor=west] at (4,-.05) {shared edge\qquad\enspace $48/64$};
\node[anchor=west,text=pine] at (4,-.57) {factor per pair\quad $48/49$};
\end{tikzpicture}
\caption{Two eligible vertices joined by a matched edge. The four outer flags are independent. Keeping the central edge oriented makes the two failure events disjoint.}
\end{figure}

\subsection{Supplying the remaining powers}
For a fixed choice of cuts, retained rows, special edge and orientations, let $a_i$ be the remaining required exponent at vertex $i$ after the normal factors, endpoint choices and cuts. Set $a_1=0$ and ignore impossible choices. At every vertex $0\le a_i\le2$. The total point dimension after the normals is $2k-3$. The oriented edges consume $s-1$ powers and the cuts consume $d$, giving
\[
            \sum_i a_i=2k-3-(s-1)-d=r-d.
\]
There remain $b+r-d$ scalar balance factors. Each $X_i$ can be supplied by at most $2(\delta_i+1)$ of them, since a row must be at $i$ or at a neighbor and each vertex supplies at most two rows. Assign the $a_i$ requested powers to rows, allowing ordered choices with repetitions for an upper estimate. Every actual assignment is represented at least once. All other rows must supply $Y$, with coefficient one. Consequently the number of choices is at most
\begin{equation}\label{eq:rowscount}
 \prod_i [2(\delta_i+1)]^{a_i}\le
 8^{r-d}(5/4)^{2t}.
\end{equation}
Indeed $2(\delta_i+1)=8(1+(\delta_i-3)/4)$, and $1+j/4\le(5/4)^j$ for each integer $j\ge0$.

\subsection{The bound below fifteen}
Sum $\ell_{e_0}$ over all special edges to get $H$. There are $\binom rd$ omission patterns. Taking the first estimate of Lemma~\ref{lem:flags} among the $2^{s-1}$ orientations gives
\begin{align}
 [\Q(c):\Q]
 &\le H\,2^{k+s-2}(7/8)^{k-t-2}
                  (5/4)^{2t}\binom rd\,8^{r-d}\label{eq:raw}\\
 &\le \frac{H}{4\cdot9^2}(8/7)^2
 \left(\frac{7\sqrt{18}}2\right)^k
 \left(\frac{25}{14}\sqrt{\frac29}\right)^t .\label{eq:basic}
\end{align}
For the second line use $\binom rd\,8^{r-d}\le(8+1)^r$ and substitute~\eqref{eq:H}. In particular the coefficient of $k$ in the exponential product comes from $2^{5/2}(7/8)\sqrt9$, and that of $t$ from $2^{1/2}(8/7)(5/4)^2/\sqrt9$.

The last base has square $625/882<1$. Taking $H\le2N$ gives prefactor $32N/3969<N/100$. Since $k\le N$, this proves the nonexceptional bound in~\eqref{eq:15}. For the strict inequality put $\rho=7\sqrt{18}/30$. Then $\rho^2=49/50<(99/100)^2$, and
\[
       N\rho^N\le\sum_{j=1}^N\rho^j<100.
\]
The cycle and zero-sine cases gave degree at most $N$ and $N=2$ was immediate. These are all covered by $2N<15^N$. This establishes the first assertion of Theorem~\ref{thm:degree} independently of the refinement.

\subsection{Pairing adjacent cubic vertices}
The estimate $7/8$ per eligible vertex discards information on every shared edge. There are enough disjoint shared edges to improve the exponential base. There are at most $t+2$ ineligible vertices, with total degree at most $3(t+2)+t=4t+6$. Counting incidences at the eligible vertices, the number of edges with both ends eligible is at least
\[
 \frac{3g-(4t+6)}{2}\ \ge\ \frac{3k-7t-12}{2}.
\]
The special edge is absent from this induced graph. A greedy matching in a graph of maximum degree three selects an edge and removes at most five edges incident to its ends at each step, including the selected edge. This remains true with multiplicities. Hence there is a matching of size $h\ge(3k-7t-12)/10$. A negative lower bound merely weakens the estimate.

Put $\xi=48/49$. The second part of Lemma~\ref{lem:flags} multiplies the right side of~\eqref{eq:basic} by at most $\xi^{(3k-7t-12)/10}$ in the revised count. The matching may depend on $e_0$ since the same lower bound applies for each choice. Also $N\ge k\ge4$, so
\[
 H\le 3N/2+t/2\le (3N/2)(13/12)^t
\]
by the binomial inequality. We obtain
\begin{align*}
 [\Q(c):\Q]&\le C_0 N A^k B_0^t,\\
 C_0&=\frac{24}{3969}\xi^{-6/5},
 & A&=\frac{7\sqrt{18}}2\,\xi^{3/10},
 & B_0&=\frac{25}{14}\sqrt{\frac29}\,\frac{13}{12}\,\xi^{-7/10}.
\end{align*}
For clarity, the rational checks for $C_0<1/156$, $1<A<369/25$ and $B_0<1$ reduce to
\[
 \left(\frac{24\cdot156}{3969}\right)^5<\xi^6,\qquad
 1<(441/2)^5\xi^3<(369/25)^{10},\qquad
 \left(\frac{625}{882}\right)^5(13/12)^{10}<\xi^7 .
\]
They follow by clearing denominators. Thus $[\Q(c):\Q]\le (N/156)A^N$ in this case. Finally
\[
 \frac{A}{74/5}<\frac{369}{370}<\exp(-1/400),
 \qquad N\exp(-N/400)\le\frac{400}{\exp(1)}<150 .
\]
The second inequality follows by maximizing $x\exp(-x/400)$ on the positive real axis and using $\exp(1)>8/3$. Together with the exceptional cases, for which $2N<(74/5)^N$, this proves~\eqref{eq:148} and finishes Theorem~\ref{thm:degree}.

\section{Geometric solutions and general characterizations}
\label{histMethods}

The bottleneck in a spherical packing is a pair, yet the proof of optimality
typically involves many more points. Three ways to see this are to follow the
contacts incident to a point, to study moments of the distribution of all pairwise
angles, and to retain joint information about subsets of the packing. Each has
led to useful exact results. We compare their conclusions with the finite
selection of a maximizing tuple.

\subsection{From pollen to an extremal distance}

Tammes's 1930 investigation began with the occurrence of pollen grains
having different numbers of apertures in the same plant species
\cite{histTammes}. The geometric question isolates the effect of a fixed
number of sites on a round surface. At angular separation $\theta$, the open
spherical caps about the sites of radius $\theta/2$ are disjoint. Conversely,
if two sites are closer than $\theta$, a midpoint of their shorter geodesic
belongs to both caps. Thus the natural variable for a cap radius is half
the angle between sites. For the Euclidean separation of the sites themselves
the variable is $2\sin(\theta/2)$.

A different radius occurs in the problem of identical balls touching a
central unit ball. If the outer balls have radius $r$ and directions $p_i$,
their centers are $(1+r)p_i$. At minimum angle $\theta<\pi$ their interiors
are disjoint exactly when
\[
       (1+r)\sin(\theta/2)\ge r,
       \qquad\text{or equivalently}\qquad
       r\le\frac{\sin(\theta/2)}{1-\sin(\theta/2)} .
\]
In particular $r=1$ tests a single threshold, $\theta\ge\pi/3$. The
thirteen-spheres theorem of Sch\"utte and van der Waerden
\cite{histKiss} excludes this threshold for thirteen outer balls. The
compactness of the configuration space then gives $d_{13}<\pi/3$.
Determining how far one must decrease the outer radius is the stronger
problem studied by Musin and Tarasov \cite{histMT13}.

The classical cases illustrate a division of labor between geometric
inequalities and analysis of individual graphs. Fejes T\'oth's bound
\cite{histFejes,histCaps} gives equality at $N=3,4,6,12$. Robinson
\cite{histRobinson} obtained the result for $24$ by refining the geometric
estimates. The work of Sch\"utte and van der Waerden
\cite{histSchutte} includes $N=5,7,8,9$. For $10$ and $11$ see Danzer
\cite{histDanzer} and the separate treatments by H\'ars and B\"or\"oczky
\cite{histHars,histBoroczky}. Musin's survey \cite[\S 1]{histMusin}
gives the historical sequence, including the distinction between the
date of Danzer's habilitation thesis and that of the English publication.
Musin and Tarasov's Theorem~1 in each of \cite{histMT13,histMT14}
specifies an arrangement, gives uniqueness up to isometry and yields
$d_{13}\simeq57.1367^\circ$ and $d_{14}\simeq55.67057^\circ$.
We give these two rounded values in degrees to facilitate comparison with the original papers. No decimal
separation enters the construction in this paper.

\subsection{What the edges record}

For unit vectors $u,v,w$ let $u\cdot v=u\cdot w=c=\cos\theta$,
where $\theta$ is the minimum angular separation and $0<\theta<\pi$.
The unit tangent directions at $u$ pointing towards $v,w$ have inner
product
\[
 \left\langle\frac{v-cu}{\sqrt{1-c^2}},\frac{w-cu}{\sqrt{1-c^2}}\right\rangle
       =\frac{v\cdot w-c^2}{1-c^2}\le\frac{c}{1+c}.
\]
If two neighbors exist then $c\ge-1/2$. In this case put
$\alpha(\theta)=\arccos(c/(1+c))$. The angle between the directions is
at least $\alpha(\theta)>\pi/3$, with equality in the lower bound
$\alpha(\theta)$ precisely when $v,w$ also touch at the minimum distance.
The circle of directions therefore contains at most five such neighbors.
This argument passes to a subgraph of the contact graph. Arguments
that require \emph{all} contacts to be present need additional care.

For example, a vertex of degree one in the full graph can move slightly
away from its sole neighbor while preserving all its strict distance
inequalities. The same observation applied to a subgraph of degree one
at that vertex provides no information about the remaining tight
inequalities. A concrete example is a regular tetrahedron with only a
single edge marked. Moving one of the marked vertices directly away from
its partner decreases its distances to the other two vertices. Indeed,
if $u,v$ are the marked pair and $w$ is either remaining vertex, the
tangent velocity $-(v+(1/3)u)$ at $u$ has dot product $4/9$ with $w$.
A search over subgraphs cannot use this apparent mobility as a reason to
discard the marking. In the determinant construction, the pairs with
strictly positive violations before taking a limit can account for only
part of the tight pairs at the limit.

Irreducible contact graphs have been enumerated for small cardinalities
\cite{histEnum}. For a sense of scale, Musin and Tarasov
\cite[\S 3.2]{histMT14} report roughly $1.5$ billion graphs at the
combinatorial stage for fourteen points. They use linear restrictions
on angles, subdivision and further geometric tests to narrow the list.
Their Proposition~3.1 restricts vertex degrees and the positions of
isolated vertices in faces. These conditions depend on the role of
the graph in that particular analysis. More generally, testing whether
an entire configuration can move at a prescribed separation raises the
rigidity questions studied by Cohn, Jiao, Kumar and Torquato
\cite{histRigidity}. They distinguish a motion involving several points
from the freedom to move a single point with its neighbors held fixed.
The determinant proof only needs a graph supporting a polynomial system along
one converging sequence. It does not require a classification of possible
motions of the limit.

\subsection{An independent certificate at twelve points}
\label{histIcos}

A useful check on the output convention comes from the linear programming
method for spherical codes \cite{histDGS}. Write $P_k$ for the Legendre
polynomial of degree $k$ normalized by $P_k(1)=1$, with the index $k$
here always an integer. For points $u_i\in S^2$ we have
\[
                 \sum_{i,j} P_k(u_i\cdot u_j)\ge0.
\]
This is the positive definiteness used in Schoenberg's theorem
\cite{histSchoenberg}. Indeed, the spherical harmonic addition formula
writes this sum as $4\pi/(2k+1)$ times the sum over an orthonormal basis
of degree-$k$ harmonics $Y$ of $|\sum_iY(u_i)|^2$, using surface area
measure. Consequently any polynomial $f=\sum_{k=0}^b f_kP_k$ with
$f_0>0$ and $f_k\ge0$ for $k>0$ gives
\[
              N^2 f_0\le \sum_{i,j} f(u_i\cdot u_j)\le N f(1)
\]
whenever $f$ is nonpositive on all off-diagonal inner products. Equality
requires every off-diagonal term to vanish. These zeros can decide the
endpoint, which is essential when a cardinality bound is used to recover
an angle.

\begin{proposition}\label{histIcosResult}
For twelve points the optimal cosine is $1/\sqrt{5}$.
\end{proposition}

\begin{proof}
Put $a=1/\sqrt{5}$. The polynomial
$f(t)=(t+1)(t+a)^2(t-a)$ is nonpositive on $[-1,a]$. Its Legendre
coefficients, in increasing order of degree, are
\[
 \frac{2(1+a)}{15},\quad
 \frac{2(1+a)}{5},\quad
 \frac47+\frac23(a-a^2),\quad
 \frac{2(1+a)}5,\quad
 \frac8{35}.
\]
They follow by substituting $t^2=(1+2P_2)/3$,
$t^3=(3P_1+2P_3)/5$ and $t^4=1/5+4P_2/7+8P_4/35$.
Since $f(1)=8(1+a)/5$, the cardinality bound gives $N\le12$.
Suppose now that twelve points had every off-diagonal inner product
strictly less than $a$. Equality forces these products to lie in
$\{-1,-a\}$. Then
\[
      \left\|\sum_i u_i\right\|^2\le12-12\cdot11a<0,
\]
a contradiction.

For attainment take the cyclic coordinate permutations of
$(0,\pm1,\pm\varphi)$ with both signs independent, where
$\varphi=(1+\sqrt5)/2$, and divide by $\sqrt{1+\varphi^2}$.
Before normalization, different positions of the zero give dot products
$\pm\varphi$. In the same position, a single sign change gives
$\pm(\varphi^2-1)=\pm\varphi$ and two sign changes give antipodes.
The maximal normalized product is $\varphi/(1+\varphi^2)=a$.
\end{proof}

Thus the maximum score at $N=12$ must equal $\sqrt{2-2/\sqrt5}$.
The argument establishes this check without constructing the determinant.
In general the quotient $f(1)/f_0$ may exceed the cardinality one wishes
to exclude. Even an exact bound of $N$ for a particular interval of
inner products requires a separate argument about equality to exclude
$N$ points on a smaller interval.

\subsection{An exact threshold in a hierarchy of packing bounds}
\label{histLevel}

The two-point test can be strengthened by considering triples.
Bachoc and Vallentin \cite{histBV} used positive semidefinite matrix
constraints to obtain bounds for kissing numbers. Cohn, de Laat and
Leijenhorst \cite{histCDL} give examples in higher dimensions where
three-point bounds establish optimality, together with methods to pass
from approximate semidefinite solutions to exact certificates. There is
also a general result when one allows sufficiently large subsets of a
configuration. The hierarchy of de Laat and Vallentin \cite{histLV}
attains the independence number of a compact topological packing graph
at a finite level. We spell out its implication for the fixed-cardinality
question. It gives another exact characterization for every $N$ and
clarifies which part of the computation remains infinite dimensional.

For $0<\theta\le\pi$, join distinct points of $S^2$ when their angle is
\emph{less} than $\theta$. Let $A(\theta)$ denote the largest cardinality
of an independent set in this graph. A finite covering by caps of radius
less than $\theta/2$ shows that $A(\theta)$ is finite. The strict
inequality in the adjacency rule implies that any finite clique is
contained in an open clique, by taking a sufficiently small neighborhood
of each of its vertices and forming the union. This puts the graph in the
setting of \cite[Definition~1]{histLV}.

Let $I_j$ be the space of independent subsets of size at most $j$,
including the empty set. Use the disjoint union of the spaces at each
cardinality, topologized by taking ordered configurations and forgetting
the order. Each of these spaces is compact because equality at the
minimum angle is permitted. Write $I_{=1}$ for the space of singletons.
For a continuous positive semidefinite kernel $K$ on $I_t\times I_t$ set
\[
        (\mathcal A_tK)(S)=
        \sum_{\substack{J,J'\subseteq S,\ J\cup J'=S\\
                         |J|,|J'|\le t}} K(J,J'),
        \qquad S\in I_{2t}.
\]
The sum is over ordered pairs. Positive semidefiniteness means that the
matrix of evaluations on any finite list of sets in $I_t$ is positive
semidefinite. The function on the left is continuous, as one sees by
using the ordered configurations separately at each cardinality.
Let $\Lambda_t(\theta)$ be the supremum of $\lambda(I_{=1})$ over
finite positive Borel measures on $I_{2t}$ subject to
\[
         \lambda(\{\varnothing\})=1,\qquad
         \int_{I_{2t}}\mathcal A_tK\,d\lambda\ge0
                 \quad\text{for every such }K.
\]
This is the measure formulation in \cite[Definition~2]{histLV}.

\begin{proposition}[A cardinality test at level $\lceil N/2\rceil$]
\label{histThreshold}
For $N\ge2$ and $t=\lceil N/2\rceil$,
\[
        d_N=\max\{\,\theta\in(0,\pi]\mid
                           \Lambda_t(\theta)\ge N\,\}.
\]
\end{proposition}

\begin{proof}
At level $N-1$ this follows from \cite[Theorem~2]{histLV} and
monotonicity in the level. To verify the stated level, we construct a
positive semidefinite kernel that depends only on cardinalities. First,
if $X$ is an independent set of size $N$, give mass one to every subset
of $X$, which is possible since $2t\ge N$. The integral is the sum of
all entries of the positive semidefinite matrix indexed by subsets of
$X$ of size at most $t$. It is nonnegative, and the measure gives
objective value $N$.

For the other direction put $M=N-1$ and suppose $A(\theta)\le M$.
We need a polynomial $p$ of degree at most $2t$ that agrees with
$M-s$ on the integers $0,\ldots,M$ and is nonnegative on the entire
real line. Set $r=2t-1$, an odd integer with $r\ge M$. Take
\[
        p(s)=x\left(1-\prod_{i=1}^r(1-x/i)\right),
        \qquad x=M-s .
\]
This has the required values since at each positive integer $x\le M$
a factor of the product vanishes. For $x<0$ the product exceeds one,
and for $x>r$ it is negative. For $x\in[k,k+1]$ with $0\le k<r$ an
integer, the factors $|i-x|$ with $i\le k$ have product at most $k!$
and those with $i>k$ have product at most $(r-k)!$. Thus
\[
           \left|\prod_{i=1}^r(1-x/i)\right|
                      \le \frac{k!(r-k)!}{r!}\le1.
\]
All three ranges give $p(s)\ge0$.

Write $p=w_1^2+w_2^2$ with real polynomials of degree at most $t$.
Indeed, every real root has even multiplicity. Taking half of each
such multiplicity and one member of each pair of conjugate nonreal
roots, with multiplicities, gives a complex factor of degree at most
$t$. Normalize it by the square root of the positive leading
coefficient and take its real and imaginary parts. In the binomial
basis write
\[
       w_\ell(s)=\sum_{j=0}^t\binom{s}{j}g_{\ell j},
       \qquad \ell=1,2.
\]
This basis exists because the falling factorials have successive
degrees from zero to $t$. Then
$K(J,J')=\sum_{\ell=1}^2g_{\ell,|J|}g_{\ell,|J'|}$
is a continuous positive semidefinite kernel. Summing by the union
of the two subsets gives
\[
     \sum_{R\subseteq S}(\mathcal A_tK)(R)
       =\sum_{\ell=1}^2\left(
           \sum_{\substack{J\subseteq S\\|J|\le t}}
                  g_{\ell,|J|}\right)^2
       =p(|S|)=M-|S|.
\]
The function with value $M$ at $\varnothing$, value $-1$ on singletons
and zero elsewhere has exactly these subset sums. Subtracting the
contributions of proper subsets inductively proves that it equals
$\mathcal A_tK$. Integration yields $\lambda(I_{=1})\le M$. This
proves the threshold equivalence, and attainment of $d_N$ gives the
maximum in the statement.
\end{proof}

Within this interpolation argument the degree is sharp. A polynomial
of degree at most $M$ agreeing with $M-s$ at $M+1$ distinct integers
would coincide with it everywhere and take negative values for $s>M$.
Thus a sum of squares of polynomials of degree at most $t'$ with the
same prescribed values requires $2t'\ge M+1=N$. This calculation gives
no obstruction to other kernels at lower levels.

The role of the hypothesis in the second half of the proof is decisive.
The formula for the subset sums uses $|S|\le M$ for every $S$ in the
integration domain. To use this kernel directly to rule out a particular
angle one would need to know that the domain contains no larger sets,
precisely the geometric issue at that angle. The proposition therefore
does not turn the definition of $\Lambda_t$ into a finite numerical
test. The proof uses positivity on the full space of subsets of size
at most $t$. It should be distinguished from the weaker $k$-point
constraints obtained by taking certain principal submatrices, as in
de Laat, Caluza Machado, de Oliveira Filho and Vallentin
\cite[\S 2]{histPoints}. The distinction persists even when the
largest cardinalities of unions appearing in the two formulations agree.
In the determinant formula both the indexing sets and the operations
on their entries are finite.

\subsection{Energy limits and exact candidate packings}

Another route to $d_N$ keeps the cardinality fixed and changes the cost.
Let $\Delta(X)$ be the least chord of a configuration $X$ of $N$
distinct sites, and let $\Delta_N=2\sin(d_N/2)$. For $s>0$ put
\[
       E_s(X)=\sum_{i<j}\|p_i-p_j\|^{-s},
       \qquad M_s=\min_X E_s(X).
\]
A minimizer exists by compactness after assigning infinite cost to
collisions. The largest term and the number of terms give
\[
       \Delta_N^{-s}\le M_s\le\binom N2\,\Delta_N^{-s},
       \qquad
       \binom{N}{2}^{-1/s}\Delta_N\le M_s^{-1/s}\le\Delta_N .
\]
For any minimizer $X_s$, the bound
$\Delta(X_s)\ge M_s^{-1/s}$ implies that every accumulation point as
$s\to\infty$ attains $\Delta_N$. Thus one can recover the value by a
limit, provided the auxiliary global minima are available. The argument
also gives a useful one-sided test for any trial configuration. If all
that is known is $E_s(X)\le B$, then every pair is separated by a chord
at least $B^{-1/s}$, independently of an optimality test for the energy.

The limit may select a special packing among many. Bondarenko, Hardin
and Saff \cite{histBond} show that for five points on $S^2$, among the
infinitely many best packings only the square-based pyramid occurs up
to isometry as a limit of global Riesz energy minimizers as
$s\to\infty$. At the other extreme, Cohn and Kumar \cite{histCK}
give conditions under which one configuration simultaneously minimizes
every completely monotone potential of squared chordal distance.
In particular these potentials include $u\mapsto u^{-s/2}$ for every
$s>0$, so the preceding estimate then implies best packing with no
need to follow a varying family of minimizers. The deformation used for
the determinant has a different purpose. Its stationary equations are
polynomial on each fixed choice of violated inequalities, with a degree
that stays bounded as the deformation parameter decreases.

The distinction between a trial packing and an optimal one also applies
to exact arithmetic. Kottwitz \cite{histKottwitz} used repulsion energy
followed by refinement with contact equations. Wang \cite{histWang}
reconstructed algebraic inner products of candidate spherical codes.
Kuznetsov and Sahinidis \cite{ks} develop a deterministic branch-and-bound approach that uses the geometry to remove equivalent subproblems. They report recovering the established Tammes results through thirteen points. Such calculations address individual instances directly, whereas the determinant order in Table~\ref{tab:sizes} makes direct expansion costly even at small cardinalities. A recent numerical approach by Vahteristo \cite{histAnneal} uses an
annealed logarithm of a sum of exponentials. These approaches motivate
a useful separation of the tasks of finding, verifying and proving
optimality of a configuration. For instance, given an exact real
symmetric $N$ by $N$ matrix $H$, the conditions
\[
              H\succeq0,\qquad H_{ii}=1,\qquad
              \operatorname{rank} H\le3
\]
suffice to realize $H$ as the Gram matrix of unit vectors in $\R^3$,
by spectral decomposition. If the maximum off-diagonal entry is $b<1$,
the resulting code proves $c_*\le b$. Proving $c_*\ge b$ requires
ruling out every such matrix whose off-diagonal entries are all
strictly below $b$. In the determinant argument it is the presence of
a true optimizer in the finite list that supplies the missing comparison.

\subsection{The scale as cardinality grows}

The limit $N\to\infty$ provides an independent check on the variable
being computed. Put $\omega_N=N\pi/(6N-12)$ for $N\ge3$. The fraction
of the sphere covered by the optimal caps is
$N(1-\cos(d_N/2))/2$. Fejes T\'oth's inequality
\cite{histFejes,histCaps}, in the density form of
\cite[Theorem~1.1]{histMusin}, bounds this by
$N(2-\csc\omega_N)/4$. Consequently
\[
       \Delta_N^2\le 4-\csc^2\omega_N
             =\frac{8\pi}{\sqrt3\,N}+O(N^{-2}).
\]
Indeed $\omega_N-\pi/6=\pi/(3(N-2))$ and the derivative of
$4-\csc^2 x$ at $\pi/6$ is $8\sqrt3$. The matching leading asymptotic
belongs to the classical work on spherical packings
\cite{histHabicht} and follows also from the general theorem of
Borodachov, Hardin and Saff \cite[Theorem~2.2]{histBHS}.
For the latter, the sphere has area $4\pi$ and its two-dimensional
Minkowski content with the usual normalization is $4\pi$, as follows
by dividing the volume between radii $1-\varepsilon$ and
$1+\varepsilon$ by $2\varepsilon$ and taking the limit. Substituting
the planar disk packing density $\pi/\sqrt{12}$ gives
\[
   \lim_{N\to\infty}\sqrt N\,d_N
     =\lim_{N\to\infty}\sqrt N\,\Delta_N
     = 2\left(\frac{\pi/\sqrt{12}}{\pi}\,4\pi\right)^{1/2}
     = \sqrt{\frac{8\pi}{\sqrt3}} .
\]
The first equality uses $2\sin(x/2)=x+O(x^3)$ near zero.
The same theorem gives equidistribution for every choice of optimal
configurations. In particular, arbitrary choices among the projected
maximizers of the finite formula have this property. For each continuous
function $f$ on the sphere, the average of $f$ at these $N$ projected
sites tends to its normalized surface integral.

Finer estimates concern the difference between this leading expression
and the true separation. A recent preprint by Zhang \cite{histZhang}
reports an upper bound of the form
$d_N\le\sqrt{8\pi/(\sqrt3\,N)}-cN^{-1+\eta/2}$ with positive constants
$c,\eta$ for sufficiently large $N$. We use no such estimate in the
proof. The finite formula still leaves open the task of obtaining
sharp, easy-to-evaluate estimates from its determinants as $N$ grows.

\section{Examples and consequences of the two bounds}\label{sec:bounds}

\subsection{Degrees at all balanced configurations}
There is a consequence for critical values beyond the global maximum. Following Kusner, Kusner, Lagarias and Shlosman \cite[Definition~4.9]{kkls}, call a configuration of distinct points balanced if its contacts support nonnegative equilibrium weights, not all zero. The tangent vectors used here differ from unit tangent vectors by a common positive factor when the separation lies in $(0,\pi)$. The two balance conventions then agree. This condition also occurs in the study of critical configurations by min-type Morse theory \cite{bbk}. Finiteness of the possible balanced radii is discussed following Theorem~4.11 in \cite{kkls}.

\begin{corollary}\label{cor:balanced}
For fixed $N\ge3$ the cosines of the least angles of balanced configurations on $S^2$ form a finite set of algebraic numbers. Each has degree bounded by~\eqref{eq:148}.
\end{corollary}
\begin{proof}
Normalize the weights to sum one and minimize the support. The proof of the degree bound uses optimality only to obtain such weights. All later arguments apply, including the degree count. To deduce finiteness one needs more than a bound on degree. There are finitely many choices of supports and chain lengths. The exceptional cases use finitely many nonzero Chebyshev equations. For each remaining graph the choices of point and multiplier charts and minors are finite. Each affine system has finitely many irreducible components, and the argument of Proposition~\ref{prop:constant} gives one constant on each component meeting the required open set. Their union over the finite choices proves the assertion.
\end{proof}

For instance, take five points equally spaced on a great circle. Uniform weights on the cycle balance at each point. The corresponding separation is $2\pi/5$, which is strictly less than the optimum $\pi/2$ proved next. Thus a list of balanced values still requires a selection rule.

\subsection{Nonuniqueness at five points}
For any five vectors in $\R^3$ there is a nonzero affine dependence, since their five augmented columns $(p_i,1)$ lie in a four-dimensional space. Split the coefficients by sign and normalize to obtain a point $v$ expressed in two ways as a convex combination of disjoint nonempty subsets. Taking the dot product of the two expressions expresses $\|v\|^2$ as a convex combination of cross inner products. They cannot all be negative. For unit vectors this gives $d_5\le\pi/2$ and the same upper bound for every larger cardinality.

Place two points at the poles and three on the equator with successive gaps $\pi/2+t,\pi/2+t,\pi-2t$ for $0<t<\pi/4$. Each gap exceeds $\pi/2$ and is less than $\pi$. Therefore all pole-to-equator pairs are contacts and the separation is $\pi/2$. Varying $t$ in $(0,\pi/6)$ varies the largest equatorial gap strictly, giving inequivalent optima since the antipodal pair is unique. Placing four equally spaced points on the equator instead gives $d_6=\pi/2$. The determinant selects a finite subset of possible optimizers. Its finiteness is compatible with this continuous family.

\subsection{A coefficient calculation for the tetrahedron}
For $N=4$ the three contact directions at each vertex of a regular tetrahedron have a unique dependence up to scaling and sum to zero. Thus the minimal support is the full graph with six edges and all weights equal. Here $k=4$, $s=6$, $b=5$, $r=d=0$ and every chain has length one. All five scalar equations must contribute $Y$. After the three normal equations have contributed $8X_2X_3X_4$, the coefficient left to compute is
\[
 [ZX_2 X_3^2 X_4^2]\,
 (X_2+Z)(X_3+Z)(X_4+Z)
 (X_2+X_3+Z)(X_2+X_4+Z)(X_3+X_4+Z).
\]
If $12$ supplies $Z$, the remaining triangle on $2,3,4$ must give one incoming edge at each vertex. There are two cyclic orientations. For $13$ or $14$ the edge $12$ has already filled the capacity at $2$, so both of its triangle edges must point away and the last direction is forced. If an edge of the triangle supplies $Z$, the two surviving edges must give one incoming edge at $3$ and one at $4$, with a unique choice in each case. The coefficient is $2+1+1+1+1+1=7$. The multihomogeneous bound at this stage is $56$. The true degree of $-1/3$ is one. The count deliberately includes complex points and contributions which need have no connection to a real optimum.

\subsection{What the size parameters measure}
Table~\ref{tab:sizes} gives the order of the full determinant, the number of standard monomials, the bound for the field of all Gram entries, and the integer upper bound obtained by taking the floor in~\eqref{eq:148}. The last column can be checked with integer arithmetic by raising the positive comparison to the tenth power, since $A^{10}=(441/2)^5(48/49)^3$. The entries are parameter calculations. They require no expansion of a packing determinant.

\begin{table}[htbp]
\centering\small
\caption{Upper bounds and matrix orders. The last two columns refer to different fields.}
\label{tab:sizes}
\begin{tabular}{rrrrr}
\toprule
$N$ & $L$ & $D$ & $K_N$ & $\lfloor N A^N/156\rfloor$\\
\midrule
4 & $1\,081\,575$ & $6\,561$ & $1\,404$ & $1\,216$\\
5 & $286\,097\,760$ & $177\,147$ & $42\,120$ & $22\,435$\\
6 & $78\,378\,960\,360$ & $4\,782\,969$ & $1\,176\,120$ & $397\,313$\\
7 & $21\,945\,588\,357\,420$ & $129\,140\,163$ & $32\,108\,076$ & $6\,840\,665$\\
8 & $6\,236\,646\,703\,759\,395$ & $3\,486\,784\,401$ & $870\,102\,324$ & $115\,374\,050$\\
\bottomrule
\end{tabular}
\end{table}

The field tower for the selected limit is
\[
 \Q\ \subseteq\ \Q(c_*)\ \subseteq\ 
 \Q\big((p_i^*\cdot p_j^*)_{i<j}\big)\ \subseteq\
 \Q\big((x_\nu^*)_{\nu=1}^m\big).
\]
For $N\ge4$ the last step has degree at most four by Theorem~\ref{alg:gram}. No comparable constant bound on the middle step follows from our argument. Indeed the stress proof discards unused vertices before counting, whereas reconstructing an optimum requires every one of them. This explains why the sharper degree bound cannot simply replace $D$ in the list construction.

\section{Conclusion}
The determinant and root operations in Section~\ref{sec:list} determine the Tammes angle for every cardinality. Two features make the comparison exact. One varying linear form keeps the point coordinates together through degeneration, and the radial inequality prevents any extraneous real root from winning with an excessive score. Independently, a minimal positive equilibrium gives an algebraic incidence problem in which coordinate slices count conjugate values even in the presence of motion.

The main computational obstacle is already visible in the order $L$ of the determinant. The restricted block and the squarefree construction reduce some of the algebra without making a direct evaluation competitive for moderate $N$. A further question is whether the smaller systems used to bound the degree of the cosine can also be made to select a full maximizing configuration with comparable size. This would require controlling extension of a stressed subconfiguration to all $N$ points.

The degree bound from equilibrium uses no estimate for the size of the determinant. Conversely, the formula produces a whole maximizing tuple even if only a proper subset supports the equilibrium. The comparison in Proposition~\ref{prop:comparison} therefore tests the original $N$-point question directly.

\subsection*{Origins of the arguments}
The comparison in this revision uses signatures of trace forms, a classical method from real algebraic geometry \cite{bpr}. The pure-power specialization follows the idea in the note \emph{Degree-controlled, division-free resultant circuits}. The arguments for simple-root lifting and propagation along a chain were also informed by the GLn treatments of power-series roots and Chebyshev traces, respectively. We give the elementary arguments explicitly in Lemma~\ref{alg:recover} and in~\eqref{eq:rec}--\eqref{eq:cheb}. The matching estimate in Section~\ref{sec:orient} refines~\eqref{eq:15}.
\clearpage
\phantomsection
\end{document}